\documentclass[11pt]{article}
\ifdefined\pdfcompresslevel\pdfcompresslevel=6\relax\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,hmargin=.77in,vmargin=.75in,footskip=23pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{inkblue}{HTML}{1C4867}
\definecolor{deepteal}{HTML}{006C69}
\definecolor{rust}{HTML}{A13D20}
\definecolor{slate}{HTML}{4B5861}
\definecolor{wash}{HTML}{DBE6ED}
\definecolor{overlap}{HTML}{8ACAC4}
\newcommand{\figtext}[3]{\put(#1,#2){\makebox(0,0){#3}}}
\newcommand{\figline}[3]{\put(#1){\line(#2){#3}}}
\newcommand{\figdot}[3]{\put(#1,#2){\circle*{#3}}}
\newcommand{\fighead}[3]{\figtext{#1}{#2}{\color{inkblue}\sffamily\bfseries #3}}
\newenvironment{drawing}[1]{%
  \centering\small\setlength{\unitlength}{1pt}%
  \begin{picture}(476,#1)}{\end{picture}\par}
\usepackage[hidelinks,unicode]{hyperref}

\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\pithere}{\pi_{\therefore}}
\newcommand{\tet}{K_4^{(3)}}
\newcommand{\half}{\tfrac12}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem*{corollary}{Corollary}
\newtheorem{conjecture}{Conjecture}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\hypersetup{pdftitle={Codegree barriers for two-part and binary tetrahedron-free palettes},
pdfauthor={Matthew Teschke}}
\title{Codegree barriers for two-part and binary tetrahedron-free palettes}
\author{Matthew Teschke}
\date{December 2026}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}%
  {-2.2ex plus -.4ex minus -.2ex}{1.2ex plus .2ex}{\normalfont\Large\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
  {-1.9ex plus -.3ex minus -.2ex}{.8ex plus .1ex}{\normalfont\large\bfseries}}
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}%
  {1.5ex plus .3ex minus .1ex}{-1em}{\normalfont\normalsize\bfseries}}
\makeatother
\begin{document}
\maketitle

\begin{abstract}
A pair of vertices with few neighbors in its own part may have many
in other parts. Can these extra neighbors raise the minimum pair
codegree above half without creating a tetrahedron?
We study $3$-graphs whose edges are determined by independent pair
colors. For two parts we describe exactly which densities
of the two kinds of mixed triples can occur together. On the positive
upper boundary both parts have zero internal density. With at most four
cross-colors, a product inequality rules out compensation above half
for all part weights and color laws.

For fair binary cross-colors the half bound holds for up to four parts
of arbitrary weights and up to eighteen equal parts. For any number
of equal parts, consider the patterns of mixed rules that occur with
positive probability. In each part choose one that maximizes the sum
of its outgoing mixed densities.
Join two parts if their chosen densities toward each other sum to more
than one. An improvement above half would force an induced four-vertex
path in every such graph. If we drop the tests with repeated part
indices, the asymptotic problem becomes equivalent to the unrestricted
Czygrinow--Nagle conjecture.
\end{abstract}
\setlength{\abovedisplayskip}{5pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{5pt plus 1pt minus 2pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt minus 1pt}
\setlength{\jot}{2pt}

\section{Introduction and main results}\label{sec:1}

Consider a $3$-uniform hypergraph whose vertices are split into two
parts. A triple with two vertices in the first part and one in the
second gives a pair in the first part a new neighbor outside it.
Triples of the opposite type do the same for pairs in the second part.
The difficulty is that two vertices in each part can already span a
tetrahedron, with two faces of each type.

We study this trade-off in \emph{palettes}, where a rule for each
triple of parts decides whether to accept a triple from the colors on
its three pairs. The uniform Tur\'an theorem bounds the density inside
each part by $1/2$. To beat half in minimum codegree, every part must
therefore make up its internal deficit by gains on mixed triples.
The $2+2$ split limits the gains available to the two parts together.
The $3+1$ split tells us how much some of those gains cost inside a
part.

Let $\mathrm{ex}_2(n,F)$ be the largest minimum pair degree among $F$-free
$3$-graphs on $n$ vertices. The codegree of $uv$ counts vertices $w$ with
$uvw$ an edge. The limit
\[
 \gamma(F)=\lim_{n\to\infty}\frac{\mathrm{ex}_2(n,F)}{n-2}
\]
exists by Mubayi and Zhao~\cite{MZ}. Czygrinow and Nagle~\cite{CN}
conjectured that $\gamma(\tet)=1/2$. Balogh, Clemen and Lidick\'y~\cite{BCL}
proved $\gamma(\tet)\le0.529$ by flag algebras. A preprint of
Correia~\cite{Correia} dated 16 December 2026 reports
$\gamma(\tet)<0.513278$ using seven-vertex flag algebras.
We have not independently replayed that certificate.
For the tetrahedron with one face deleted, Falgas-Ravry, Pikhurko,
Vaughan and Volec~\cite{FPVV} proved the corresponding value $1/4$.

\paragraph{Why half?}
In R\"odl's construction~\cite{Rodl,CN}, take independent fair bits
$c_{ij}$ on pairs and accept $i<j<k$ precisely when $c_{ij}\ne c_{ik}$.
The first vertex of a tetrahedron would require three different bits.
Conditional on a pair's bit, its $n-2$ extension tests are independent
and fair. Concentration and a union bound give all codegrees $n/2+o(n)$.
This construction also works recursively. Apply the rule whenever
a triple meets an initial segment and put any tetrahedron-free system
with relative minimum codegree $1/2-o(1)$ on the remaining vertices.
Each pair in the terminal block extends to half the prefix up to
$o(n)$, while the first vertex still precludes every crossing tetrahedron.
For related non-uniqueness questions for larger cliques see
Falgas-Ravry~\cite{FR}.

\paragraph{The model.}
Take $M$ ordered parts with positive masses $\mu_i$ summing to one
and an order within each part. Each pair independently draws a color
from a probability space depending only on the unordered pair of parts.
Write $\lambda_i$ for the within-part law and $\pi_{ij}$ for a cross law.
Each rule is a measurable indicator of three colors. Within part $i$,
the rule $P_i$ reads the slots $12,13,23$ in vertex order. For two
vertices of $i$ and one of $j$, the internal color $u$ selects a
relation $R_{ij}(u)$ on the square of the cross space. This
\emph{mixed section} tests the two cross-colors in the order of the
vertices of $i$. A transversal on $i<j<k$ reads $ij,ik,jk$. We require
that for every multiset of four parts the probability of accepting all
four faces is zero. We always use product-measurable
representatives and discard colors of mass zero on finite alphabets.

Denote the symmetric array of acceptance probabilities by $d$, with
$d_{iii}=a_i$, $d_{iij}=t_{ij}$ and $d_{ijk}=h_{ijk}$ on distinct
indices. Put $D_i=1/2-a_i$ and define the matrix $D=(\bar d_{ij})$ by
\[
 \bar d_{ij}=\sum_k\mu_k d_{ijk},\qquad
 \bar d_{ii}=\mu_i a_i+\sum_{j\ne i}\mu_j t_{ij}.
\]
These codegrees average over pair colors and positions. In samples with
proportions tending to $\mu$, bounded differences give each constituent
triple density up to $o(1)$ with high probability. Double counting then
gives the displayed pair means.
If the two endpoints independently choose their parts with law $\nu$,
their mean codegree is $\nu^TD\nu$. Here $\nu$ varies over the closed
simplex $\Delta_{M-1}$ and the extension law $\mu$ stays fixed. Thus
$\min_{\nu\in\Delta_{M-1}}\nu^TD\nu\le1/2$ rules out minimum codegree
above half by a fixed amount in this model.

\paragraph{The two mixed densities.}
Place the four cross-colors of a $2+2$ split in a square with rows
$(x,y)$ and $(z,w)$. For fixed internal colors one relation tests
both rows and the other tests both columns. This gives the following
obstruction.

\begin{theorem}[Mixed densities]\label{thm:frontier}
Call relations $R,S\subseteq\Omega^2$ on a probability space compatible if
\begin{equation}\label{eq:rectangle}
 R(x,y)R(z,w)S(x,z)S(y,w)=0
 \quad\text{almost surely on four independent draws}.
\end{equation}
Write $r=|R|$, $s=|S|$ for product measures, interchanging the
relations so $r\ge s$. Over all probability spaces the attainable region is
\[
                  0\le s\le r\le 1-s^2.
\]
If $s>0$ and $r=1-s^2$, then modulo null sets
$R=\Omega^2\setminus Y^2$ and $S=\Omega\times Y$ or $Y\times\Omega$
for some $|Y|=s$, allowing exchange of $R,S$ if $r=s$.
The same region holds for the ordered mixed means $t_{ij},t_{ji}$.
On its positive upper boundary both interior densities $a_i,a_j$ vanish.
In particular the sharp bounds are $r+s\le5/4$ and
$\min(r,s)\le(\sqrt5-1)/2$.
\end{theorem}

\begin{corollary}
If all mixed sections are symmetric almost everywhere and $M\ge2$, then
$t_{ij}+t_{ji}\le1$ and $\min_i\bar d_{ii}<1/2$.
\end{corollary}

\paragraph{The cost inside a part.}
The mixed region allows both densities to exceed half. To decide
whether the excesses suffice, we need quantitative bounds on the
interiors. We first give two ways to detect a loss of internal density,
one from a set of colors and the other from a score on individual colors.

\begin{theorem}[Internal deficits]\label{thm:deficit}
For an internal rule of density $a$, almost every triple of independent
colors has at most four accepted labeled permutations. If four are
accepted, the two omitted orders cannot be reversals. For an independent
class of mass $0<f<1$ (almost no accepted triples within it), the sum
$C_2$ of the three conditional densities with exactly two colors in the
class is at most two. For $1/2\le f\le1$ we have
$1/2-a\ge2(f-1/2)^2$. If a measurable score $w\le1$ has mean $m>0$
and sums to at most zero on almost every accepted triple, then
\[
 \tfrac12-a\ge (7m+m^2+m^3)/18.
\]
\end{theorem}

For two parts, the product of the excesses is the natural quantity.
If both diagonal means exceed half, then
$\mu_A D_A<\mu_B(t_{AB}-1/2)$ and
$\mu_B D_B<\mu_A(t_{BA}-1/2)$. Multiplying eliminates the part weights.

\begin{theorem}[Two parts]\label{thm:two}
With parts $A,B$ and at most four cross-colors,
$\min(\bar d_{AA},\bar d_{BB})\le1/2$ for all part and color laws.
Write $a=a_A,b=a_B,t=t_{AB},s=t_{BA}$. If $t,s>1/2$, then
\[
 (\half-a)(\half-b)\ge c^2(t-\half)(s-\half),
\]
where $c=3/2$ for at most three cross-colors and $c=1$ for four.
\end{theorem}

\paragraph{Many parts and two cross-colors.}
With more parts, different neighbors can supply the gains in different
rows. We test a pair of rows together by choosing both endpoints
independently and uniformly from their two part indices.

For binary cross laws put $\beta_{ij}=\Pr(0)\in(0,1)$,
$\tau=\max_{i<j}|\beta_{ij}-1/2|$ and let $L$ be the minimum of $\nu^TD\nu$
over simplex vertices and edge midpoints. A binary mask is a relation on
the two bits. A loop is an entry
$(x,x)$, and a star is the complement of one loop. An active cell at $i$
specifies a vector of outgoing masks of positive joint probability. For
equal parts select one active cell per row
maximizing $\sum_{j\ne i}(|R_{ij}(u)|-2)$, counting entries.
In this simultaneous selection mark $ij$ if its two sizes sum to more than four.

\begin{theorem}[Binary cross-colors]\label{thm:binary}
For fair bits, $t_{ji}>0$ implies $D_i\ge(5/3)(t_{ij}-1/2)$.
For $2\le M\le4$ with fair bits one has $\min_i\bar d_{ii}\le1/2$
at arbitrary part weights. Moreover $L\le1/2$ in each of the following cases.
\begin{itemize}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
\item For any $M\ge2$, bits are fair, parts are equal and some simultaneous
selection has either no induced $P_4$ (four vertices spanning exactly a
path of marks) or no unmarked star opposite a mask of size at most one.
\item $2\le M\le18$ and $2\sum_i|M\mu_i-1|+12M\tau\le10^{-7}$.
\item $2\le M\le8$, $\max_i a_i\le1/128$ and $\tau\le1/3072$.
\item Bits are fair and whenever an active mask has size at least three,
some active opposite mask contains a loop.
\end{itemize}
Put $s=\sum_i\mu_i^2$. For arbitrary biases, if $s\le1/5$ and on every
pair the two bits have loop probabilities above half at opposite
endpoints, then $\mu^TD\mu\le1/2$.
For \emph{arbitrary cross spaces and laws}, if
$\sum_i\mu_i^2a_i\le(5s-1)/8$, then $\min_i\bar d_{ii}\le1/2$.
\end{theorem}

All four theorems allow arbitrary measurable interiors.

\paragraph{Organization of the paper.}
Section~\ref{sec:2} determines the mixed region from the rectangle
obstruction and derives the internal deficit bounds. Section~\ref{sec:3}
couples the two interiors by reweighting their colors, which gives
the product inequality. Section~\ref{sec:4} turns the midpoint tests
into constraints on a graph of marked pairs and uses them to prove
the binary bounds. Section~\ref{sec:5} explains why requiring distinct
indices recovers the unrestricted asymptotic problem and states the
remaining conjectures. Appendix~\ref{sec:appendix} gives the finite
census, additional two-part estimates and examples that delimit the
scope of the tests. In particular, Theorem~\ref{thm:flat} gives a
sharp factor of seven for flat codegrees. The standalone exact-arithmetic
verification suite for the finite certificates in this paper is available
in the companion repository
\href{https://github.com/Tchotchke/math-companions/tree/main/codegree-k4-palettes}{github.com/Tchotchke/math-companions}.

\section{The mixed-density frontier and internal deficits}\label{sec:2}

Up to null sets, the common arcs of two compatible relations cannot
form a directed walk of length two. This separates the common arcs
across a cut. Counting missing entries on the two sides gives the sharp
boundary in Figure~\ref{fig:region}. We then turn to the $3+1$ split
and bound the internal density by counting the orders in which three
colors can be accepted.

\paragraph{One-palette input.}
We use the September 2026 theorem of Buci\'c~\cite[Theorem~1]{Bucic}
and independently Kielak, Kr\'al', Lamaison, Liu, Shu and
Wu~\cite[Theorem~1]{KKLLSW} that $\pithere(\tet)=1/2$.
Here the uniform density is the supremum of $d$ for which arbitrarily
large $F$-free graphs satisfy $e(U)\ge d\binom{|U|}3-\eta n^3$
for every vertex subset $U$, for each $\eta>0$. Lamaison's
equivalence~\cite[Theorem~1.1]{Lam} identifies this supremum with
that of finite ordered palette densities excluding $F$ under every
ordering and pair coloring. For the tetrahedron all orders are equivalent.

In particular $a_i\le1/2$, also after any absolutely continuous
change of $\lambda_i$. To see this directly in the measurable case,
the new sixfold product preserves the forbidden null event. Sample
the pair colors on $n$ ordered vertices. Almost surely no tetrahedron
occurs. For fixed $U$, the expected edge count is the new density times
$\binom{|U|}3$. Changing one color affects at most $n$ edges.
The bounded differences inequality bounds the probability of error
above $\eta n^3$ by $2\exp(-4\eta^2 n^2)$. A union bound over $2^n$
sets proves the claim.

\begin{proof}[Proof of Theorem~\ref{thm:frontier}]
Write $D'=R\cap S$ and regard its entries as directed arcs.

\noindent\textit{The directed-walk cut.}\enspace
Let $K(x,w)=\int D'(x,y)D'(y,w)\,dy$ measure the possible middle
points of a two-step walk from $x$ to $w$. Two such walks through
$y$ and $z$ supply all four entries of \eqref{eq:rectangle}.
Thus the integral of its left side dominates $\int K(x,w)^2\,dx\,dw$.
It follows that
$\int d^-_{D'}(y)d^+_{D'}(y)\,dy=\int K=0$, with $d^-,d^+$
the two section measures. Taking $A=\{d^+_{D'}>0\}$, $B=A^c$,
we have $D'\subseteq A\times B$ modulo null sets.
Put $a=|A|, b=|B|, d=|D'|$. Then
$\delta=r+s-1\le d\le ab\le1/4$.

Interchanging $y,z$ exchanges the roles of $R,S$, so assume $r\ge s$.
For $s=0$ the bound is immediate. Suppose $s>0$ and $r\ge1-s^2$.
We will show that equality is forced and identify the two relations.
We have $\delta\ge s(1-s)$, $1-r\le s^2$ and $s\le5/8$ by
$2s\le r+s\le5/4$.

\begin{figure}[htbp]
\begin{drawing}{201}
  \fighead{111}{194}{The rectangle and its cut}
  \fighead{359}{194}{Attainable densities}
  {\color{wash}\linethickness{.6pt}\figline{226,3}{0,1}{197}}%
  {\color{inkblue}\linethickness{1.1pt}
   \figline{30,126}{1,0}{55}\figline{30,164}{1,0}{55}}%
  {\color{deepteal}\linethickness{1.1pt}
   \figline{30,126}{0,1}{38}\figline{85,126}{0,1}{38}}%
  \figdot{30}{164}{4}\figdot{85}{164}{4}\figdot{30}{126}{4}\figdot{85}{126}{4}
  \figtext{22}{171}{$x$}\figtext{93}{171}{$y$}
  \figtext{22}{119}{$z$}\figtext{93}{119}{$w$}
  \figtext{57.5}{171}{\color{inkblue}$R$}\figtext{57.5}{119}{\color{inkblue}$R$}
  \figtext{20}{145}{\color{deepteal}$S$}\figtext{95}{145}{\color{deepteal}$S$}
  \put(180,144){\color{overlap}\rule{26pt}{26pt}}%
  \put(154,118){\framebox(52,52){}}%
  \figline{180,118}{0,1}{52}\figline{154,144}{1,0}{52}
  \figtext{167}{178}{$A$}\figtext{193}{178}{$B$}
  \figtext{145}{157}{$A$}\figtext{145}{131}{$B$}
  \figtext{193}{157}{$D'$}
  \figtext{57.5}{103}{$2+2$ split}
  \figtext{177}{103}{$D'\subseteq A\times B$}
  \put(31,21){\color{wash}\rule{28pt}{56pt}}%
  \put(59,49){\color{overlap}\rule{28pt}{28pt}}%
  \put(152,21){\color{wash}\rule{28pt}{28pt}}%
  \put(152,49){\color{overlap}\rule{28pt}{28pt}}%
  \multiput(31,21)(93,0){2}{%
    \put(0,0){\framebox(56,56){}}%
    \figline{28,0}{0,1}{56}\figline{0,28}{1,0}{56}
    \figtext{14}{65}{$Y^c$}\figtext{42}{65}{$Y$}
    \figtext{-12}{42}{$Y^c$}\figtext{-12}{14}{$Y$}
    \figtext{42}{42}{$D'$}}%
  \figtext{59}{7}{$R=\Omega^2\setminus Y^2$}
  \figtext{152}{7}{$S=\Omega\times Y$}
  {\color{overlap}\linethickness{.55pt}
    \figline{266,22}{0,1}{151.90}
    \figline{270,26}{0,1}{147.59}
    \figline{274,30}{0,1}{143.08}
    \figline{278,34}{0,1}{138.36}
    \figline{282,38}{0,1}{133.44}
    \figline{286,42}{0,1}{128.31}
    \figline{290,46}{0,1}{122.97}
    \figline{294,50}{0,1}{117.44}
    \figline{298,54}{0,1}{111.69}
    \figline{302,58}{0,1}{105.74}
    \figline{306,62}{0,1}{99.59}
    \figline{310,66}{0,1}{93.23}
    \figline{314,70}{0,1}{86.67}
    \figline{318,74}{0,1}{79.90}
    \figline{322,78}{0,1}{72.92}
    \figline{326,82}{0,1}{65.74}
    \figline{330,86}{0,1}{58.36}
    \figline{334,90}{0,1}{50.77}
    \figline{338,94}{0,1}{42.97}
    \figline{342,98}{0,1}{34.97}
    \figline{346,102}{0,1}{26.77}
    \figline{350,106}{0,1}{18.36}
    \figline{354,110}{0,1}{9.74}
    \figline{358,114}{0,1}{0.92}
  }%
  {\color{slate}\linethickness{.45pt}
   \put(262,18){\vector(0,1){165}}\put(262,18){\vector(1,0){130}}%
   \figline{259,174}{1,0}{3}\figline{259,135}{1,0}{3}
   \figline{340,15}{0,1}{3}
   \multiput(262,135)(3,0){26}{\line(1,0){1}}%
   \multiput(340,18)(0,3){39}{\line(0,1){1}}}%
  \figtext{251}{182}{$r$}\figtext{400}{18}{$s$}
  \figtext{252}{172}{$1$}\figtext{252}{135}{$\tfrac34$}
  \figtext{253}{11}{$0$}\figtext{340}{6}{$\tfrac12$}
  {\color{slate}\linethickness{.7pt}\multiput(262,174)(6,-6){19}{\qbezier(0,0)(1.8,-1.8)(3.6,-3.6)}}%
  {\color{rust}\linethickness{.8pt}\figline{295,180}{1,-1}{76}}%
  {\color{inkblue}\linethickness{1.05pt}
   \figline{262,18}{1,1}{96.413}
   \qbezier(262,174)(310.2065,174)(358.413,114.413)}%
  {\color{deepteal}\figdot{358.413}{114.413}{5.4}}%
  {\color{rust}\figdot{340}{135}{5.4}}%
  \figtext{308}{39}{\color{inkblue}$r=s$}
  {\color{inkblue}\linethickness{.45pt}
   \figline{315,156}{2,1}{43}
   \figtext{398}{173}{$r=1-s^2$}
   \figtext{398}{159}{$a_i=a_j=0\ (s>0)$}}%
  {\color{rust}\linethickness{.45pt}
   \figline{345,135}{1,0}{25}
   \figtext{406}{135}{$r+s=5/4$}}%
  {\color{deepteal}\linethickness{.45pt}
   \figline{363,114.413}{1,0}{15}
   \figtext{398}{114.413}{$(g,g)$}
   \figtext{410}{99}{$g=(\sqrt5-1)/2$}}%
  \figtext{415}{63}{\color{slate}$r+s=1$}
  \figtext{415}{49}{\color{slate}\footnotesize symmetric ceiling}
\end{drawing}
\caption{The common arcs lie across a cut. In the extremal pair shown,
$A=Y^c$, $B=Y$ and the darker block is $D'=R\cap S$. The hatching
shows $0\le s\le r\le1-s^2$. The tangent at $(1/2,3/4)$ gives the
sharp sum bound. Symmetric sections lie on or below the dashed line.}
\label{fig:region}
\end{figure}

\noindent\textit{One cut suffices when $s\le1/2$.}\enspace
Since $(a-s)(b-s)=ab-s(1-s)\ge0$, we have $s\le a,b\le1-s$.
Two entries $D'(x,z),D'(y,w)$ force a missing $R$ entry at $(x,y)$
or $(z,w)$ almost surely. On $A^2\times B^2$ a union bound gives
\[
 \delta^2\le d^2\le b^2|A^2\setminus R|+a^2|B^2\setminus R|
 \le\max(a,b)^2 s^2\le (1-s)^2s^2\le\delta^2 .
\]
Thus $r=1-s^2$, $\max(a,b)=1-s$, $d=\delta=ab$, $D'=A\times B$
and $R\cup S=\Omega^2$, modulo null sets. If $s<1/2$, the larger
coefficient forces all missing mass $s^2$ into the smaller square,
which it fills. If $s=1/2$, the full intersection block and
\eqref{eq:rectangle} give $|R\cap A^2||R\cap B^2|=0$, again leaving
one square missing. Write it as $Y^2$. Then $S=Y^2\cup(A\times B)$,
a strip in one of the two orientations.

\noindent\textit{A second cut when $s=1/2+\alpha>1/2$.}\enspace
The first cut is now nearly balanced. We compare it with the cut
obtained by transposing one relation. Two errors enter the comparison.
Write $h=|a-1/2|$. The mass missing from the intersection block is
$m=ab-d$, and the mass missing from the union is
$n=d-\delta=|(R\cup S)^c|$. Thus
\[
 0\le e=m+n=ab-\delta\le\alpha^2-h^2\le1/64 .
\]
In particular $h\le\alpha\le1/8$. Exchanging the rows of the rectangle
transposes only $S$. Applying the first cut argument again gives
$R\cap S^\top\subseteq C\times E$ with $E=C^c$.
Swapping $R,S$ transposes this intersection and preserves $D'$.
Swap them and reverse the second cut if necessary so that
$p=|A\cap E|$, $q=|B\cap C|$ satisfy $\ell=p+q\le1/2$.
After this possible exchange $s$ still denotes the original smaller
density, so $|R|\ge s$.

For $(x,y)\in D'\cap(A\times B)$, a reverse $S$ arc puts $(x,y)$ in
$C\times E$, and a reverse $R$ arc puts it in $E\times C$ almost surely.
Pairs in $A\times B$ on the same side of the second cut thus either
miss $D'$ or have neither reverse arc. Consequently
\[
 p(b-q)+q(a-p)\le m+n=e,\qquad |R\cap(B\times A)|\le m+pq.
\]
The left side of the first inequality is at least $3\ell/8-\ell^2/2\ge\ell/8$.
Hence $pq\le16e^2\le e/4$.

\noindent\textit{Recovering the missing square.}\enspace
The reverse block of $R$ is small, so its two diagonal blocks must
carry most of the remaining mass. Put $u=|R\cap A^2|$, $v=|R\cap B^2|$.
On $A^2\times B^2$ both $R$ entries and both $D'$ entries cannot
occur together, by \eqref{eq:rectangle}. Thus
\[
 uv\le (ab)^2-d^2=2abm-m^2\le m/2,\qquad
 u+v\ge s-ab-m-pq\ge1/4+\alpha-m-pq .
\]
The smaller of $u,v$ is at most $\sqrt{m/2}<3\alpha/4$ and
$m+pq\le5e/4\le5\alpha/32$. The larger exceeds $1/4$, so the smaller
is at most $2m$. Summing over the four blocks gives
\[
 s\le|R|\le ab+(1/2+h)^2+3m+pq\le1/2+h+13e/4 .
\]
If $h<\alpha$, then $13e/4\le(13/4)(\alpha-h)(\alpha+h)<\alpha-h$,
a contradiction. Thus $h=\alpha$, $e=0$, $\delta=ab=s(1-s)$ and
$r=1-s^2$. In particular on the boundary $e=\alpha^2-h^2$ and
$\alpha\le(\sqrt5-2)/2<1/8$ by $r\ge s$.
Now $D'=A\times B$, the union is full, $R$ has no reverse block
and $uv=0$. Its diagonal mass is at least $s-ab=s^2$, so it fills
exactly the larger square $Y^2$. In this labeling $R$ is the strip of
mass $s$ and $S$ the complement of $Y^2$.

\noindent\textit{Attainment.}\enspace
On the unit interval take $S=\Omega\times Y$, $|Y|=s$ and any measurable
subrelation $R$ of $\Omega^2\setminus Y^2$ of mass $r$ (possible by
atomlessness). The two $S$ entries would force $(z,w)\in Y^2$.
Constant mixed sections and empty interiors therefore realize every
point. Maximizing $1+s-s^2$ gives $5/4$ at $s=1/2$, and $s\le1-s^2$
is tight at $(\sqrt5-1)/2$.

\noindent\textit{From sections to means.}\enspace
For a palette the $2+2$ exclusion makes opposite sections compatible
for almost every pair of internal colors. Sets approaching both
essential suprema have positive product measure. Thus the bound holds
at the two suprema together by continuity. In unordered coordinates
it reads $\min(r+s^2,s+r^2)\le1$, since for $r\ge s$ and $r+s>1$
the first expression is smaller or equal, and for $r+s\le1$ both
are at most one. It passes to the two means by monotonicity. On the
positive upper boundary the minimum equals one and increases strictly
with either coordinate. Each section mass must therefore equal its
essential supremum almost surely.

\noindent\textit{Why both interiors vanish.}\enspace
Fix a typical section on one side. A strip determines its base $Y$
and hence the opposite square complement. Conversely, the complement
determines $Y$ by its deficient rows. Even at equal masses the two
roles are distinguishable since only the complement is symmetric.
Fixing a typical partner in turn, Fubini gives one common $Y$ up to
null sets. Almost all strips contain $Y^2$ in either orientation,
and almost all opposite sections contain $(Y^c)^2$. Three independent
cross draws in $Y$ or in $Y^c$ thus pass all three mixed tests on
the respective side almost surely under conditioning. Both events
have positive probability. The $3+1$ exclusions force $a_i=a_j=0$.
\end{proof}

\begin{remark}
With four separately prescribed edge relations the critical minimum
density for a transversal $C_4$ is $2/3$ by
Nagy~\cite[Theorem~4.6]{Nagy}. Repeating two relations on a common
space in \eqref{eq:rectangle} lowers it to $(\sqrt5-1)/2$.
\end{remark}

\begin{proof}[Proof of the symmetric case]
For symmetric sections the intersection in the first cut is symmetric
and hence null. Averaging gives $t_{ij}+t_{ji}\le1$ and
\[
 \sum_i\mu_i\bar d_{ii}
 =\sum_i\mu_i^2a_i+\sum_{i<j}\mu_i\mu_j(t_{ij}+t_{ji})\le1/2.
\]
Equality requires all $a_i=1/2$ and almost every pair of opposite
sections complementary. For any fixed pair of parts, Fubini then makes
each family constant modulo null sets, by fixing a typical partner.
Color the pairs of six independent cross draws by the two complementary
relations. There is a monochromatic triangle, by inspecting three
like-colored neighbors of one vertex. Some relation therefore has
positive triangle probability. By independence the $3+1$ exclusion
forces its internal density to vanish, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:deficit}]
For distinct colors the obstruction formed by the following four words
appears in the
permutation hexagon of Kielak et al.~\cite[\S3, Figs.~2--4]{KKLLSW}.
We decouple opposite edges to use the obstruction on measurable
spaces and derive the independent-class and fractional-cover deficits.

\noindent\textit{The permutation bound.}\enspace
Assign colors $(a',b',c',c',b',a')$ in lexicographic edge order on
four vertices. The face words are $a'b'c',a'c'b',b'c'a',c'b'a'$, omitting
the reversal pair with middle label $a'$. Relabeling shows that five accepted
orders suffice, as do four whose two omissions are reversals.

This argument holds almost surely on three independent draws, counting
orders of the formal labels even when their values agree. Indeed, if
the identified assignment succeeds with positive probability, freeze
all variables except one shared by opposite edges. No face reads both
occurrences. A joint good section of mass $b$ gives success probability
at least $b^2$ after replacing the shared draw by two independent ones.
Integration preserves positivity. Repeating for each shared variable
gives an ordinary tetrahedron with positive probability. In particular
the symmetrized indicator is at most $2/3$ almost everywhere.

\noindent\textit{Reweighting an independent class.}\enspace
For an independent class of mass $0<f<1$, let $C_j$ sum the conditional
densities for the $\binom3j$ placements of exactly $j$ class members.
Then $C_3=0$ and $2C_2\le4$ by drawing twice inside and once outside
and counting labeled orders. Giving the two classes equal mass yields
$C_0+C_1+C_2\le4$ by the one-palette bound. For $f\ge1/2$,
\[
 a=\sum_{j=0}^2 C_j f^j(1-f)^{3-j}
 \le f(1-f)\{4(1-f)+(2f-1)C_2\}\le2f(1-f).
\]
At $f=1$ the density vanishes.

\noindent\textit{From a fractional cover to a pair of draws.}\enspace
Put $c=(1-w)/3$, $t=1-m$. Costs are
nonnegative with mean $t/3$ and sum to at least one on accepted triples.
At $t=0$ the claim follows at once. Give each draw a fresh independent
uniform tie breaker $U$ and assign it rank
\[
 s=\Pr(c'>c\mid c)+U\Pr(c'=c\mid c)
\]
using an independent cost $c'$. For $0<v<1$ choose a quantile $b$ with
$\Pr(c>b)\le v\le\Pr(c\ge b)$. Ranks below $v$ come from costs above
$b$ and mass $v-\Pr(c>b)$ at $b$, up to null sets. Thus ranks are uniform.
The largest of three ranks singles out a cheapest draw almost surely.
Conditioning on this draw leaves a covering problem for the other two.

Fix that draw, of cost $\ell$ and rank $s>t$, and restrict the other
two independent draws to ranks below $s$, an event of mass $s^2$.
Their individual costs are at least $\ell$ and have mean at most
$u=t/(3s)<1/3$. Hence $\ell\le u$ and the shifted costs
$(c-\ell)/(1-3\ell)$ are nonnegative with mean at most
$(u-\ell)/(1-3\ell)\le u$. Their sum must be at least one for acceptance.

\noindent\textit{Rounding the two costs.}\enspace
Clip the shifted costs at one. For a common threshold $\theta$ uniform
in $(0,1/2)$ send $x$ to $0,1/2,1$ according as $x<\theta$,
$\theta\le x\le1-\theta$ or $x>1-\theta$. Every covered pair stays
covered, and each rounded expectation equals the clipped value. Some
single threshold therefore has rounded mean at most $u$. If the masses
assigned to one and one half are $A,B$, respectively, then $A+B/2\le u$.
For this fixed threshold
the probability of coverage is bounded by
\[
 2A-A^2+B^2\le2A-A^2+4(u-A)^2\le2u-u^2,
\]
the final gap being $(u-A)(2-5u+3A)\ge0$.

\noindent\textit{Integrating over the largest rank.}\enspace
On ranks below $t$ the conditional law is absolutely continuous, so the
one-palette bound applies. On the remaining triples use the permutation
cap and choose the largest rank in three ways. Integrating gives
\[
 a\le t^3/2+\int_t^1 2s^2(2u-u^2)\,ds
 =2t/3-2t^2/9+t^3/18=\half-(7m+m^2+m^3)/18 .
 \qedhere
\]
\end{proof}

\begin{remark}[Test laws]
For a cross triple with exchangeable law $\rho$, the score
$w(u)=3\Pr_\rho(R_{ij}(u)(X,Y)=1)-2$ satisfies the hypothesis if
the $3+1$ exclusion holds under this test law. At most two of the
three mixed tests then succeed on an accepted internal triple, and
their pair marginals agree. Absolute continuity
$\rho\ll\pi_{ij}^{\otimes3}$ suffices. For a singular test take uniform
$[0,1]$ cross-colors, all first-side sections $[x=y]$, empty opposite
sections and R\"odl's internal rule. The diagonal draw $(X,X,X)$ gives
score one everywhere at deficit
zero, illustrating why the exclusion must hold under the chosen law. The
finite loop tests below use supported atoms.
\end{remark}

\section{Two-part codegree bounds through four cross-colors}\label{sec:3}

To prove Theorem~\ref{thm:two} we compare the product of the two
mixed gains with the product of the internal deficits. For two
cross-colors a single loop on each side controls the comparison.
For three or four, we vary the internal color law on one side while
holding a dense mask on the other side fixed. Counting permutations at
a maximum will then give a bound that we can use on both sides.

Write $a=a_1$, $b=a_2$, $t=t_{12}$ and $s=t_{21}$. We may assume
$t,s>1/2$, since otherwise one diagonal is at most half. We will
prove $D_1D_2>0$ and bound the ratio
\[
 Q=\frac{(t-1/2)(s-1/2)}{D_1D_2}.
\]
Discard null cross-colors. On each side, group internal colors that
induce the same mixed mask on the remaining alphabet $\Omega$. Call
the positive-mass cells \emph{types} and identify each with its mask. All
opposite types are compatible by the $2+2$
exclusion. By $3+1$, an internal order $(F,G,L)$ is forbidden almost
surely on the corresponding cells whenever
\begin{equation}\label{eq:two-triangle}
 F(x,y)G(x,z)L(y,z)=1\qquad\text{for some }x,y,z\in\Omega.
\end{equation}
We call $(x,y,z)$ a \emph{triangle witness} for this order. It rules
out the order because every such assignment has positive probability.
We may vary the type masses freely, keeping the conditional laws fixed. All resulting
internal laws are absolutely continuous with respect to the original ones.

\subsection{Two cross-colors}

For an exchangeable cross triple $(U,V,W)$ put
$w(F)=3\Pr(F(U,V)=1)-2$. Almost surely on accepted orders the three
scores sum to at most zero. Indeed at most two tests in
\eqref{eq:two-triangle} succeed, and all three pairs have the same law.
Since $w\le1$, Theorem~\ref{thm:deficit} gives
$D_i\ge 7\E w/18$ on either side. A class of types all sharing a loop
is independent by the same triangle test.

A single cross-color precludes positive mixed densities on both sides
simultaneously. For two colors, let
$X,Y$ have masses $x\le y$. Choose a mask of density above half on each
side. Each needs a loop since $2xy\le1/2$, and they cannot share one.
Exchanging sides, the first has loop $XX$ and both arrows, since one
arrow would give at most $x$. Thus $y^2<1/2$. Every first-side mask omits $YY$,
and every opposite mask omits $XX$ and has at most one arrow, by the
rectangle on $(X,Y,Y,X)$.

For the score test, permute $XXY$ uniformly. The three possible
ordered pairs are $XX,XY,YX$, each equally likely. Thus the score of
a first-side mask is its number of entries minus two. Two copies of the
three-entry mask extend any
nonempty third edge by putting $X$ at their common vertex.
With one copy, suppose each other mask contains $XX$ or both arrows.
Use all $X$'s if both have $XX$. If only one does, assign $Y$ to the
vertex outside that edge. If neither does, assign $Y$ to their common
vertex. In each case a triangle results. By the score bound the mean
loop and arrow counts $\ell,m$ satisfy
$\ell+m\le2+18D_1/7$ and $m\le2$, giving
\[
 t=x^2(\ell+m)+x(y-x)m\le 2xy+\tfrac{18}{7}x^2D_1.
\]
On the other side let $1/2+u$ be the mass of types containing $YY$.
Since at most one arrow is present in each mask,
$0<s-1/2\le y^2u-x^2/2$, so $u>0$. The independent-class bound gives
$D_2\ge2u^2\ge 4x^2(s-1/2)/y^4$, the last comparison by
$2(u-x^2/y^2)^2\ge0$. Thus both deficits are positive and
$Q\le9y^4/14<9/56<4/9$.

\subsection{Coupling the two variational problems}

Fix an opposite mask $S$ and distinguish one mask $H$ on the side
whose internal law we vary. The derivative of the internal density
involves one draw from $H$ and two further draws, with masks $I,J$.
To bound this derivative we must be able to average the same inequality
over all pairs $I,J$. The order of these choices matters
(Figure~\ref{fig:cap}).

\begin{lemma}[Common test, computer-assisted]\label{lem:two-cap}
Let $C\in\{3,4\}$ and $p\in\Delta_{C-1}$, allowing zero coordinates.
For relations on these $C$ colors set
$\delta(F)=2\sum_{xy\in F}p_xp_y-1$, and take $c=3/2,1$ for $C=3,4$
respectively. Require compatibility \eqref{eq:rectangle} on all color
assignments. Fix a compatible pair $S,H$ and allow any $I,J$ each
compatible with $S$, subject to
\[
 Y=\delta(S)>0,\qquad X=\delta(H)>0,\qquad
 V=\delta(I)\le X,\qquad W=\delta(J)\le X.
\]
Then $X+Y\le1/2$ by Theorem~\ref{thm:frontier}. Among the six labeled
permutations of $H,I,J$ count those without a witness in
\eqref{eq:two-triangle}. Let $K$ be this count capped at four.
For $C=4$ lower the cap to three if exactly two orders have witnesses
and they are reversals.
Put $v=V/X$, $w=W/X$ and $r=cY\le3/4$. For each fixed $(p,S,H)$
there is \emph{one common test} below that holds simultaneously for
every such $I,J$ and every integer $k_0\le k\le K$.

The first two tests are
\[
 \begin{array}{ccl}
 \mathrm A & k_0=1 & \min(v,w)\le 1-k/(2-r),\\
 \mathrm B & k_0=2 & \min(v,w)\le (7-4k)/3,\qquad r\le5/8.
 \end{array}
\]
For four colors we also allow any row below, requiring $r\le h$ and
either $\min(v,w)\le m_k$ or $v+w\le s_k$ at each threshold.
\[
\begin{array}{cccccc}
 h & k_0 & (m_1,m_2,m_3,m_4)&(s_1,s_2,s_3,s_4)&\alpha&\beta\\ \hline
 1/4&1&(3,-2,-7,-11)/8 &(16,7,-3,-19)/12&17/16&5/8\\
 1/8&2&(8,0,-7,-15)/8 &(16,7,-2,-14)/8 &4/5&11/40\\
 1/8&1&(3,-1,-5,-9)/7 &(32,16,-3,-30)/24&9/8&5/8
\end{array}
\]
\end{lemma}

Section~\ref{sec:simplex} gives the finite verification. If compatibility
is imposed only on the support, erase all entries involving null colors
before the test. Densities are unchanged and erasing witnesses can only
increase the cap or leave it unchanged.
By Theorem~\ref{thm:deficit}, $K$ bounds the number of accepted orders
almost surely on independent conditional draws, even for coincident types.

\paragraph{Why the reversal check matters.}
On $0,1,2,3$ take masses $(11,3,3,3)/20$ and
\[
 S=\{0\}\times\Omega,\quad H=\Omega^2\setminus\{(0,0)\},\quad
 I=\{1,3\}\times\{2\},\quad J=I^\top .
\]
The masks $H,I,J$ all avoid $(0,0)$ and hence are compatible with $S$.
Here $|S|=11/20$, $|H|=279/400$ and $|I|=|J|=9/200$.
The orders $IHJ,JHI$ have witnesses $(1,2,1),(2,1,2)$.
In every other order $I,J$ would need a common tail or a common head.
Thus four orders survive the triangle test. Taking all four would
accept the faces of $(H,I,J,J,I,H)$ on opposite edges, in the
sense of the decoupling argument in Section~\ref{sec:2}. The cap therefore
drops from four to three. To obtain $K=4$
by deleting mask entries in this branch, one must first eliminate
at least one of the two witnesses.

\begin{figure}[htbp]
\begin{drawing}{132}
  \fighead{114}{125}{Variational coupling}
  \fighead{354}{125}{The four-color example}
  {\color{wash}\linethickness{.6pt}\figline{234,4}{0,1}{125}}%
  \figtext{114}{104}{Fix $p,S,H$ and choose the test.}
  {\color{inkblue}\put(114,96){\vector(0,-1){13}}}%
  \figtext{114}{73}{Draw $I,J$ independently from the same law.}
  \figtext{114}{57}{Count the admissible orders of $H,I,J$.}
  {\color{inkblue}\put(114,49){\vector(0,-1){13}}}%
  \figtext{114}{26}{Average the cap over both draws.}
  \figtext{114}{9}{\color{inkblue}$6a_H\le\E K\le3-cY(1+2T/X)$}
  {\color{slate}\linethickness{.65pt}
    \figline{294,83}{3,1}{60}\figline{354,103}{3,-1}{60}
    \figline{294,83}{0,-1}{52}\figline{414,83}{0,-1}{52}
    \figline{294,31}{3,-1}{60}\figline{354,11}{3,1}{60}}%
  {\color{inkblue}\figdot{294}{83}{4}\figdot{294}{31}{4}
   \figdot{414}{83}{4}\figdot{414}{31}{4}
   \figtext{274}{83}{$IJH$}\figtext{274}{31}{$JIH$}
   \figtext{434}{83}{$HIJ$}\figtext{434}{31}{$HJI$}}%
  {\color{rust}
   \figtext{354}{103}{\fcolorbox{rust}{white}{$IHJ$}}%
   \figtext{354}{11}{\fcolorbox{rust}{white}{$JHI$}}}%
  \figtext{354}{70}{\small Four survive}
  \figtext{354}{56}{\small the triangle test}
  \figtext{354}{38}{\color{rust}\normalsize$K=3$}
\end{drawing}
\caption{At a maximum with $T>0$ the same test bounds every pair
of auxiliary masks. In the hexagon, adjacent orders differ by swapping
neighboring letters. The two boxed orders have triangle witnesses.
Since they are reversals, at most three of the other four can be accepted.}
\label{fig:cap}
\end{figure}

\begin{corollary}
Fix $p,S,H$ as in Lemma~\ref{lem:two-cap}. Draw $I,J$ independently from the same law on
the indicated masks. If $T=\E V>0$, then
\begin{equation}\label{eq:two-cap}
 \E K\le 3-cY(1+2T/X).
\end{equation}
\end{corollary}
\begin{proof}
Put $z=T/X\in(0,1]$. Use the common test of Lemma~\ref{lem:two-cap}
before taking expectations.

\noindent\textit{Tests A and B.}\enspace
For the two tests take, respectively,
$u(v)=\max(0,1-(2-r)(1-v)/4)$ and $u(v)=\max(0,(3+v)/4)$.
Both lie in $[0,1]$. At $k=K$ the tests give
$K\le4-d u(v)u(w)$ with $d=4,3$ respectively, also trivial below
$k_0$. By independence it suffices that
$d(\E u(v))^2\ge1+r(1+2z)$. Dropping the truncation gives a positive
lower bound on the mean. The resulting differences, using $r\le5/8$
in B, are bounded below respectively by
\[
 r^2/4+(2-2r-r^2/2)z+(1-r/2)^2z^2,\qquad
 3(z-1/3)^2/16+1/24,
\]
both nonnegative.

\noindent\textit{The three table rows.}\enspace
Fix a row and set $f=m_4$, $F(v,w)=3-h-\alpha(v+w)-\beta vw$.
It decreases weakly in each variable on $[f,1]^2$ since
$\alpha+\beta f\ge0$. Direct substitution gives
\[
 F(f,1)\ge4,\quad F(1,1)\ge k_0-1,\quad
 F(m_k,1)\ge k,\quad F(s_k/2,s_k/2)\ge k.
\]
Here $m_k,s_k/2\in[f,1]$. Thus $K\le F(\max(f,v),\max(f,w))$.
The first bound covers clipping and the second covers $K<k_0$.
Otherwise use the minimum test or replace both variables by their
average, which can only decrease $F$, and use the sum test.
With $z'=\E\max(f,v)\ge z$, independence and $\alpha\ge h\ge r$ give
$\E K\le F(z',z')\le F(z,z)\le3-r(1+2z)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:two}]
It remains to treat three and four cross-colors.
Let $X_0,Y_0$ be the original maxima of $\delta$ on the two sides.
Fix $S$ attaining $Y_0$ and keep $\lambda=cY_0/X_0$ fixed.
Maximize $a+\lambda(t-1/2)$ over first-side type masses with $t\ge1/2$.
This is a cubic polynomial on a compact set. At $t=1/2$ it is at most
half by the one-palette bound.

Suppose the maximum exceeds half. At a maximizer take an active type $H$
of largest current value $X$ and put $T=2t-1$, so $0<T\le X\le X_0$.
To define $a_H$, choose one of the three slots uniformly and draw its
color conditionally from $H$. Draw the other two colors independently
from the maximizing law. Then $a_H$ is the probability of acceptance.
Moving toward unit mass on $H$ is locally feasible in both directions,
with zero direction on singleton support. Differentiating the objective
and using that its value exceeds half gives
\[
 3(a_H-a)+\lambda(|H|-t)=0,\qquad
 6a_H>3-\lambda(X+2T)\ge 3-cY_0(1+2T/X).
\]
Drawing $I,J$ from the maximizing law gives $\E V=T$.
Each slot of the distinguished draw occurs twice among the permutations,
so $6a_H$ is the expected number of accepted labeled orders, at most
$\E K$. This contradicts \eqref{eq:two-cap}.

Returning to the original law, we obtain
$D_1\ge(cY_0/X_0)(t-1/2)$. Exchanging sides gives
$D_2\ge(cX_0/Y_0)(s-1/2)$, so $Q\le c^{-2}$.
Finally, two diagonals above half would require
$\mu_1D_1<\mu_2(t-1/2)$ and $\mu_2D_2<\mu_1(s-1/2)$,
whose product contradicts the bound on $Q$ in every case.
\end{proof}

\subsection{Verification of Lemma~\ref{lem:two-cap} on the simplex}\label{sec:simplex}

The finite check has two tasks. It must cover a continuum of color
laws, and at each law it must certify one test for all the auxiliary
masks. We handle the first task by polynomial inequalities on closed
simplices and the second by grouping masks between inclusion bounds.

\paragraph{The conflict graph.}
Number the colors from zero and encode $i\to j$ by bit $Ci+j$.
For every two arcs $(x,z),(y,w)$ of $S$ put a conflict between $(x,y)$
and $(z,w)$. Compatible masks are exactly the independent sets, excluding
looped vertices. We enumerate nonempty $S$ up to simultaneous relabeling of colors
and weights, and up to transposition of $S$, which only exchanges the
conflicting entries.

\paragraph{Certifying a sign on a simplex.}
On a simplex with vertices $P_i/N$ write $p=\sum q_iP_i/N$ in barycentric
coordinates. The coefficients of $\delta(F)$ on the nonnegative basis
$q_i^2,2q_iq_j$ for $i<j$, multiplied by $N^2$, are
\[
 -N^2+\sum_{ab\in F}(P_{ia}P_{jb}+P_{ib}P_{ja}).
\]
The basis sums to one. Nonpositive coefficients certify a nonpositive
polynomial. Discard a case if $X$, $Y$ or a positive combination has
nonpositive coefficients. Elsewhere one may add nonnegative multiples of $X,Y$
before a sign test. After clearing denominators, a minimum test asks whether at least
one of two expressions is nonpositive. It suffices to certify either
sign separately or to show that a positive weighted sum of the two
expressions is nonpositive.

For A the expression to bound above by zero for $Z=V$ or $W$ is
\[
 \frac{(2-r)(Z-X)+kX}{2-r}=Z+(k/2-1)X+\frac{krX}{2(2-r)}.
\]
This increases with $Y$. Take $U$ to be the lesser of the largest
coefficient of $Y$ and $1/2$ rounded up to a multiple of $1/N^2$.
One may substitute $U$ for $Y$, or bound $X/(2-r)$ alone by the
largest coefficient of $X$ divided by $2-cU$, or by $1/4$ since
$4X\le 2-4Y\le2-r$.
For $C=3$, $k=4$, the sharper $3X/(2-r)\le2/3$ is used only after
checking $36X+12Y\le16$. The direct quartic check multiplies by $2-r$
and pairs the two orders of each product of basis terms, or collects
equal monomials with their multiplicities. At $k=1$, $Z\le0$ suffices.

\paragraph{Intervals of masks.}
For three colors enumerate all compatible masks, testing unordered
pairs including equal masks. Passing the single-mask threshold at four
suffices for all smaller thresholds. For four colors branch on inclusion
of each entry to list maximal independent sets, deleting neighbors on
inclusion and rejecting leaves with an addable omitted entry. Cover
their submasks by intervals $\ell\subseteq H\subseteq h'$. Use $\ell$ for
triangle witnesses and the upper or lower endpoint for positive or
negative coefficients of $X$, respectively. In particular, in the
undivided test A the coefficient $k-2+r$ is nonnegative for $k\ge2$.
A single test must cover the interval or it is split on a free bit.

\paragraph{Deleting triangle witnesses.}
Consider a possible failure at threshold $k$ in such an
interval. Start $I,J$ below an unordered pair of maximal masks. With
$P\subseteq I\subseteq P\cup A$ and $J\subseteq B$, a missing triangle
for $H,I,J$ is still missing for $\ell,P,J$ in the same order. To enforce
the absence of a witness for a given order we must
therefore delete a set of entries from $B$. The six orders give the
six Boolean products
\[
 \ell P,\quad P\ell,\quad \ell^\top P,\quad P^\top\ell,\quad
 \ell P^\top,\quad P\ell^\top.
\]
For example $(\ell,J,P)$ deletes $\ell P$. For each choice of $k$
orders remove the union of their products from $B$. This leaves the
largest possible $J$ for these absences. Skip the choice if this mask
already passes the single-mask test.
If at four absences the remaining witnesses are reversals, a qualifying
subpair must lose another witness, so try every fifth deletion. A
threshold proved at the upper masks covers all subpairs by monotonicity.
Otherwise split a free bit of $I$ or report the test unresolved.
Allowing either $V$ or $W$ to exceed $X$ only enlarges the search.

\paragraph{Subdivision and final counts.}
If none of the tests covers a cell, we subdivide it. For three colors
start with the full
simplex except at $S=79$, where all six coordinate orders are used.
Each sorted simplex is spanned by uniform laws on successive prefixes,
by taking successive coordinate differences. For four colors masks
$3,7,15$ all forbid exactly entry $00$. Sort coordinates $1,2,3$ in
decreasing order. The images of $3,7$ remain contained in $15$, which
only increases $Y$ and strengthens the tests. For $15$ use $p_0\ge1/2$,
the simplex spanned by $e_0$ and its midpoints with the three sorted
prefix laws on $1,2,3$. For other partners, if the full simplex fails,
take the four corners $p_i\ge1/2$ and cone the eight faces of the
remaining octahedron to the uniform law. Subsequent splits bisect a
longest edge, replacing one endpoint in each child by the midpoint.
The two closed children cover the parent. Both programs require every
leaf to pass, with assertions enabled and signed overflow trapping.
The common denominators $N$ are at most $1536$ and $4096$ respectively.
The counts of partner orbits, closed leaves and maximum bisection depth are
$(73,319,8)$ and $(1739,25223,11)$, including the two containments
in the orbit count. This proves the common-test assertion. The rational checks
use the same threshold table and also verify the examples below.

\subsection{The maximum ratio in a two-type family}

How large can $Q$ be? We can optimize it exactly in a family built
from the strip and square complement of Theorem~\ref{thm:frontier}.
Partition $\Omega$ into $X,Y$ with $Y$ of mass $y$. Take
\[
 R_0=Y\times\Omega,\qquad R_1=X\times Y,\qquad
 S=\Omega^2\setminus Y^2
\]
with first-side type masses $f=1/2+u,1-f$ and only $S$ opposite.
A rectangle would require an $S$ entry in $Y^2$ on the two tails
or the two heads. Here
$s=1-y^2$ and $t-1/2=y^2u-(1-y)^2/2$, so $1/2<y<1/\sqrt2$
and $u>0$ in our regime. Three independent draws in $X$ force $b=0$ via $3+1$.
Three in $Y$ make type zero independent, so $a\le2f(1-f)$ even with arbitrarily
many copies of each type. Equality holds for the internal rule
$\ind[i\ne j]$ on types $(i,j,k)$. Three edges at the first vertex
cannot have pairwise distinct types, and a mixed triangle would need
a common tail in $X$ and $Y$.

Consequently
\[
 Q\le\frac{(1/2-y^2)(y^2u-(1-y)^2/2)}{u^2}
 \le G(y)=\frac{(1-2y^2)y^4}{4(1-y)^2}.
\]
The difference between the last two bounds is $(1-2y^2)(y^2u-(1-y)^2)^2/(4u^2(1-y)^2)$.
The sign of $G'$ is that of $4y^3-6y^2-y+2$, whose derivative
$-1-12y(1-y)$ is negative. The unique root $y_*$ of the cubic in our
interval satisfies
\[
 0.6270508441825<y_*<0.6270508441826,\qquad
 0.059358437807<G(y_*)<0.059358437809.
\]
Indeed substitution gives opposite signs at the endpoints, and bounding
each factor of $G$ there gives the second interval. Since
$u=(1-y_*)^2/y_*^2<1/2$ is feasible, $G(y_*)$ is the family maximum
and a lower bound on the unrestricted supremum.
At $y=5/8$, $f=43/50$ we get
$(a,b,t,s)=(301/1250,0,73/128,39/64)$ and $Q=4375/73728$.
Splitting colors into positive copies preserves all these examples.

\subsection{Minimal three-atom obstructions to averaging}

The examples below explain why we allow a choice of test and why
we distinguish individual orders. We identify atoms with singletons.
Unless specified otherwise,
$S=\Omega^2\setminus Y^2$ has density $0.51$ and each opposite mask
lies in a strip into or out of $Y$, ensuring compatibility.

\paragraph{The choice of test.}
Give $A,B,E$ masses $(0.300,0.434,0.266)$ and set $Y=B\cup E$. Take
\[
 H=(A\cup B)\times Y,\qquad I=(A\times Y)\cup(Y\times B),\qquad
 J=(Y\times\Omega)\setminus B^2.
\]
Their densities are $0.5138,0.5138,0.511644$. The only order without
a triangle is $(H,J,I)$. Write $X,V,W$ again for the respective
normalized densities. At $k=1$ with $r=c\delta(S)$ the expression
$(2-r)(\min(V,W)-X)+X$ is $0.01906224$ for $c=1$ and
$0.01910536$ for $c=3/2$. Test A fails. Interchanging $H,I$ creates
a triangle despite their identical block densities $(0,1,0,31/50)$
on $A,Y$. The tails of $H\cap S$ form $A$ while those of $J\cap S$ form $Y$.
For $H=J=Y\times\Omega$, $I=A\times Y$, only the two orders with
$I$ last have witnesses. They are not reversals, so $K=4$ and
$3\min(V,W)+9X=1.86>0$ violates B. The two failures use different $H$.

\paragraph{Fixed source cuts.}
For a designated pair $H,S$ of densities above half, take the common
refinement of the two bipartitions given by the sets of tails of
$H\cap S$ and $H\cap S^\top$. Even the two diagonal blocks of the
first cut can both be occupied by another compatible mask.
Indeed take $A,E,Y$ of masses $(0.20,0.29,0.51)$,
$S=\Omega\times Y$ and $H=(A\times Y)\cup(\Omega\times(A\cup E))$.
The cut separates $A$ from $E\cup Y$. The mask
$\Omega^2\setminus(Y^2\cup(A\times E)\cup(E\times A))$ has block
densities $(1,51/80,51/80,3799/6400)$ in row order. Both masks
avoid $Y^2$, as required by this $S$.

Keep the internal palettes and rectangle exclusions, but replace
triangle exclusion for each accepted order by
\[
 F_{UV}+G_{UW}+L_{VW}\le2
\]
for all choices of blocks $U,V,W$, allowing repetitions. Subscripts denote
conditional densities. These necessary inequalities follow by independent
sampling within blocks.

Return to $S=\Omega^2\setminus Y^2$. Take $A,E,Y$ of masses
$(0.03,0.27,0.70)$ and
$H=(A\cup Y)\times Y$, $L=H^\top$. Both intersections equal
$A\times Y$. On $A,E\cup Y$ the matrices are
$\left(\begin{smallmatrix}0&u\\0&u^2\end{smallmatrix}\right)$
and its transpose, $u=70/97$. Even over all orders the largest block
sum is $2u+u^2=18480/9409<2$. Use the internal rule $\ind[i\ne j]$
on $H,L$ and the empty palette opposite. Both first-side masks have
density $0.511$, so maximizing $a+\lambda(t-1/2)$ over their masses
gives $1/2+0.011\lambda$ at equal weights. The relaxed product fails
there since $D_1=0$. In fact every order has a triangle on $Y^2$.
This example concerns the fixed cuts, since refining at $Y$ detects
the violation.

\paragraph{All exchangeable triples.}
Keep the rectangle exclusions but impose on scalar deficits only the
exchangeable score bounds and the bounds for classes forced independent
by \eqref{eq:two-triangle}, at the given law. Take $A,B,E$ of masses
$(0.30,0.35,0.35)$, $Y=B\cup E$, and give equal weight to
\[
 H=Y\times\Omega,\qquad L=(A\times Y)\cup(B\times E).
\]
Then $t=0.51625$. For each of the ten multisets of three atoms, permute
it uniformly. The maximum sum of the three pair probabilities averaged
over $H,L$ is two. These laws generate all exchangeable triples by
mixtures, so every mean score is nonpositive. Only $(L,H,L)$ of the
eight orders lacks a triangle. Indeed the first $L$ step from $Y$
must end in $E$, with no outgoing $L$ step.
Thus the whole class is not forced independent and every proper type
class has mass at most half. The scalar choice $D_1=0,D_2=1/2$ passes
both bounds, taking the empty palette opposite, yet
$(t-1/2)(s-1/2)=13/80000$. No internal rule realizes this choice,
since $a\le1/8$. For fixed $H$ the caps at $HH,HL,LH,LL$ are
$0,0,0,2$, the last counting the two labeled copies of $L$.

\paragraph{Why three atoms are necessary.}
With two atoms, a designated
intersection is nonempty by the density sum, and its source cut separates
the atoms by compatibility. The block inequalities then detect every
triangle. For the scalar relaxation the two-color proof needs only the $XXY$
score bound, the trivial bound of two arrows and independence of the
opposite loop class. Both failures persist under splitting atoms into copies,
since exchangeable laws project to exchangeable laws and the block
densities and triangle tests are unchanged.

\section{Binary multi-part palettes}\label{sec:4}

To prove Theorem~\ref{thm:binary}, we first bound the gain in a
single mixed direction. We choose all outgoing masks at a vertex
together to see which gains can coexist. For each marked pair, a
midpoint test limits the total loss on triples with a third part. For
equal weights and fair bits the losses are integers, so if
every test beats half we can sum over a matching to force an induced
path (Figure~\ref{fig:path}).

\subsection{Stars and the diagonal tests}

Encode an arc $(x,y)$ by bit $2x+y$ of a mask, starting at zero.
At $i$ partition the internal colors by the entire vector
$(R_{ij}(u))_{j\ne i}$. Only cells of positive mass are active. Write
$\ell_{ij}(x)$ for the mass carrying loop $xx$. Opposite active masks
$A,B$ must be compatible, meaning that
$A(x,y)A(z,w)B(x,z)B(y,w)=0$ for every choice of bits. Also, for almost
every accepted internal triple, its three masks $A,B,C$ towards any
one part admit no triangle $A(x,y)B(x,z)C(y,z)=1$. These are the
$2+2$ and $3+1$ exclusions. In particular each loop class is independent.

Here and throughout this section $|A|$ counts entries, irrespective
of their probabilities. For fair bits write $r(A)=|A|-2$, $x_{ij}=\E r(R_{ij})=4t_{ij}-2$
and $\delta_i=4D_i$. For a fixed direction abbreviate $x=x_{ij}$,
$a=a_i$. We may vary the masses of its active masks, retaining their
conditional internal laws. Every resulting law is absolutely continuous
with respect to the original one. As in Section~\ref{sec:3}, at a
maximum of $a+\lambda x$ on this finite simplex, differentiation towards
any mask $H$ of positive mass there gives
\begin{equation}\label{eq:binvar}
 3(a_H-a)+\lambda(r(H)-x)=0.
\end{equation}
Indeed the objective is polynomial and the direction is reversible on
the supporting face. Here $a_H$ conditions a uniformly chosen slot on $H$.
With one draw conditional on $H$ and two independent ordinary draws,
$6a_H$ is the expected number of accepted labeled permutations. By
Section~\ref{sec:2} we may bound this by counting the orders passing the triangle
test, capping at four before taking expectation, even for coincident masks.

\begin{lemma}[The cost of a star]\label{lem:binstar}
For fair bits and $t_{ji}>0$ we have $D_i\ge(5/3)(t_{ij}-1/2)$.
\end{lemma}
\begin{proof}
A nonempty reverse mask precludes both loops together. Of the twelve
remaining masks only the stars $7,14$ have size above two. A star contains
all arcs except one loop, and its center is the other loop's bit.
Suppose the maximum with $\lambda=5/12$ exceeds half. Then $x>0$ by the
internal bound. Choose a most frequent star $H$ at this maximum.
By \eqref{eq:binvar}, $6a_H>13/6-5x/3$.

Let $f,p,g$ be the masses of stars, masks of size at most one, and
two-entry masks. Write $z\le p$ for the mass of the empty mask.
Then $x=f-p-z$.

We bound $6a_H$ by separating the possible companions of $H$.
If both have size two, at most two permutations pass. This follows by
testing both stars, all $5^2$ ordered companions and all eight bit
triples in each order. Two stars of like center extend any nonempty
third mask by using the center at their common vertex. For unlike centers
failure requires both other vertices to avoid their respective centers,
leaving at most one failing third arc. Thus two stars and any third mask
of size at least two always give a triangle. For pairs with a small
companion we start with the cap of four.
We can subtract all four when a singleton meets another copy of $H$.
This event has mass at least $f(p-z)$ because $H$ is a most frequent
star and the singleton can be in either slot. Hence
\[
 6a_H\le 2g^2+8p-4p^2-4f(p-z)
 =2-2x+2xz+2z^2-(2x+4z)g .
\]
We next show that this upper bound forces a large independent class
of stars. Subtract $13/6-5x/3$ from the last expression and call the
difference $F(g,z)$. We must have $F(g,z)>0$.
Since $2p=1-x-z-g$, we have $z\le U=(1-x)/3$. Now $F(g,z)\le F(0,z)$,
increasing in $z$ at $g=0$, and
\[
 F(0,U)=(2x+1)(1-4x)/18,\qquad F(0,1/4)=(4x-1)/24.
\]
Thus $x<1/4$ and $z>1/4$. Put $G=1/18-x/9$. Since
$F(G,U)-F(G,z)=2(U-z)(x+U+z-2G)\ge0$ and
$F(G,U)=-(20x^2+1)/54$, we get $g<G$. Hence
$f-1/2=(x+z-g)/2>b=(7/36+10x/9)/2$.
The stars form an independent class, so Theorem~\ref{thm:deficit} gives
$D_i>2b^2$. This contradicts the maximum since
$2592(2b^2-5x/12)=(40x-13/2)^2+27/4$.
\end{proof}

The hypothesis $t_{ji}>0$ is essential. With a full mask facing an
empty mask and both interiors empty, the bound would require $1/2\ge5/6$.

\begin{proposition}[The diagonal test through four parts]
For fair bits and $M\le4$, some $\bar d_{ii}\le1/2$ for any part weights.
\end{proposition}
\begin{proof}
Call a direction improving if its mixed density exceeds half.
Orient $ij$ from $i$ if $t_{ij}>1/2$. If the reverse density is positive,
a forward star must occur. Against it only one loop and at most one
off-diagonal arc are possible, so the reverse cannot improve.
Complete unoriented pairs arbitrarily. Call an arc heavy if it improves
and its reverse density is zero, and light otherwise. Suppose all
diagonals improve. A sink component inherits this property after
normalization since outside contributions are at most half. Thus assume
strong connectivity. A singleton cannot improve, and two vertices have a sink. On three
vertices the only remaining case is a cycle with positive outgoing
excesses $e_i$. Divide each diagonal gain
inequality by $e_i$ and sum. The gains total the head weights, hence one.
Each light tail costs at least $\kappa\mu_i$ at itself, $\kappa=5/3$, by the lemma.
Each heavy tail costs $\mu_i/(2e_j)\ge\mu_i$ at its head $j$, a contradiction.

\noindent\textit{Reducing the four-vertex case to linear inequalities.}\enspace
The 24 strong orientations among the 64 on four vertices are relabelings
of $ab,ac,bc,bd,cd,da$, as checked by testing proper sink subsets.
At a vertex $i$ let $I,O$ be the total weights of its heavy in- and
outneighbors, $P$ that of its light outneighbors, and $u$ the largest
light outgoing excess or zero if none is positive. A positive light
excess requires a star and is at most $1/4$. Since $D_i\ge\kappa u$,
\[
 0<(O-I)/2+u(P-\kappa\mu_i),\qquad I<O+P/2 .
\]
Thus use the strict row $3(O-I)>0$ if $O>I$, and otherwise
$3P-5\mu_i+6(O-I)>0$ since then $u>0$. Allow the first row whenever
there is a heavy outgoing arc and the second whenever there is a light
one. Over all $2^6$ assignments this gives $6^2\,2^2=144$ choices.
For 138 the checker exhibits a nonzero nonnegative integer combination
of the four rows with all coefficients nonpositive, testing the listed
multipliers directly.

\noindent\textit{The six remaining choices.}\enspace
In each case $da$ is heavy and $bc,bd,cd$ are light.
Scale the weights to $(A,B,C,1)$. Then
$C<1/\kappa$, $B<(1+C)/\kappa$ and $B+C>1$. The only outgoing arc
$cd$ at $c$ must improve. If $bd$ does not, the diagonal at $b$ requires
$C>\kappa B$, giving $B+C<(1+1/\kappa)/\kappa=24/25$.
Thus both $bd$ and $cd$ improve. Against each resulting star the
surviving loop
has mass at most $(1+v)/2$ at $d$, where $v=\sqrt{2D_d}$, by the
independent-class bound.
Thus each reverse density is at most $(3+v)/8$. At $d$ we obtain
$A>v^2+(B+C)(1-v)/4\ge(v-1/8)^2+15/64$.
For heaviness indicators $h_b,h_c$ of $ab,ac$ the second rows give
$C<C_*=(1-2h_c\,15/64)/\kappa$ and $B<B_*=(1+C_*-2h_b\,15/64)/\kappa$.
All four substitutions give $(1+h_b)B_*+(1+h_c)C_*\le783/400<2$, contradicting
$I<O+P/2$ at $a$.
\end{proof}

\subsection{Simultaneous masks and transversal cubes}

\paragraph{Doubling a vertex.}
For distinct $i,j,k$, let $T_{ijk}$ be the set of accepted points in
the binary cube with coordinates $ij,ik,jk$.
If $(x,y,z),(x',y',z)\in T_{ijk}$, even equal, no active cell at $i$
can carry both $(x,x')$ towards $j$ and $(y,y')$ towards $k$. Otherwise,
doubling $i$ gives a $2+1+1$ tetrahedron with positive
probability. We apply this test in both orders at all three vertices. In
particular $\ell_{ij}(x)+\ell_{ik}(y)\le1$
on accepted points. Rejected points need not obey this bound, as seen
by allowing just the two full mixed directions out of one part.
The restriction to supported colors matters as well. With atomless
uniform colors on
three parts, empty interiors and all transversals allowed, assign each
color's loop to one endpoint according to its half interval and allow
no other mixed arcs. Every mixed face has probability zero, yet some
accepted points have loop sum two.

\paragraph{Choosing one cell per row.}
For fair bits fix $W>0$, take $w_i=W\mu_i$ and put
$n_{ijk}=8h_{ijk}=|T_{ijk}|$. Recall that $h_{ijk}=d_{ijk}$ is the
density of an accepted transversal on three distinct parts.
At each part choose one active cell maximizing
$R_i(u)=\sum_{j\ne i}w_jr(R_{ij}(u))$. Write $S_i$ for its score,
$A_{ij}$ for its masks and $r_{ij}=r(A_{ij})$. Maximizing separately
towards $j$ and $k$ could combine masks that
never occur together, invalidating the doubled-vertex test.

The two-index quantity $h_{ij}=r_{ij}+r_{ji}$ is an integer
score for the selected pair of masks. Put $q_{ij}=(-h_{ij})_+$.
Mark pairs with $h_{ij}>0$ and call those with $h_{ij}<0$ negative.
The scaled vertex and midpoint excesses are
\begin{equation}\label{eq:binmid}
\begin{aligned}
 Q_i&=4W(\bar d_{ii}-1/2)=\E R_i-w_i\delta_i,\\
 E_{ij}&=16W\big((\bar d_{ii}+2\bar d_{ij}+\bar d_{jj})/4-1/2\big)\\
 &=Q_i+Q_j+2w_ix_{ij}+2w_jx_{ji}+\sum_{k\ne i,j}w_k(n_{ijk}-4).
\end{aligned}
\end{equation}
Of the 256 ordered pairs of opposite masks, 113 are compatible.
Exactly eight are marked. Each has $h_{ij}=1$ and consists of a star
facing a strip (a full row or column) at the missing loop.
In star-first order they are $(7,10),(7,12),(14,3),(14,5)$.
Thus $x_{ij}+x_{ji}\le1$ on every pair. On a mark with star at $i$
write $x=x_{ij},y=x_{ji}$. All masks at $i$ lie in that star, and
$y\le g-1$ for the surviving loop mass $g$ at $j$. Hence
\begin{equation}\label{eq:binends}
 2x-\delta_i\le 1/3,\qquad 2y-\delta_j\le-7/8.
\end{equation}
The first inequality follows from Lemma~\ref{lem:binstar} and $x\le1$.
For the second, $g<1/2$ gives $2y<-1$. For $g\ge1/2$ use the
independent-class bound and
$2(g-1)-2(2g-1)^2=-7/8-8(g-5/8)^2$.

An unmarked pair need not have $x_{ij}+x_{ji}\le0$. For example, use
three equal parts with empty interiors and empty transversals.
At $i$ take the two vectors $(7,0),(3,15)$ towards $j,k$ equally often,
at $j$ take $10$ towards $i$, and use empty masks elsewhere.
The maximizing vector $(3,15)$ leaves $ij$ unmarked although
$x_{ij}+x_{ji}=1/2$.

\paragraph{Losses on a triangle.}
On unmarked pairs let $f_{ki}$ equal $1,1/4,0$ for $|A_{ki}|$ equal
to four, three or less than three, respectively. Set it to zero on marks.
For a mark $e=ij$ put
\[
 b_{ek}=4-n_{ijk}-h_{ik}-h_{jk},\qquad
 l_{ek}=4-n_{ijk}-r_{ik}-r_{jk}=b_{ek}+r_{ki}+r_{kj}.
\]
The loss $b_{ek}$ includes the scores in both directions on $ik,jk$.
The loss $l_{ek}$ counts only the directions from $e$ to $k$. We need
\begin{equation}\label{eq:bincube}
 4b_{ek}\ge q_{jk}(1-f_{ki})+q_{ik}(1-f_{kj})\ge0,\qquad l_{ek}\ge-1.
\end{equation}
Three marks force $n_{ijk}\le2$. If a second pair is marked and the
third negative then $b_{ek}\ge1$.
For $l_{ek}$ to be negative, the outgoing sizes must be three and four
and $n_{ijk}=2$.

To verify these assertions, take all $8\cdot113^2=102152$ ordered profiles.
For each vertex discard from the 256 subsets of the cube all those
containing both points of any forbidden ordered pair described above.
Write $N_{ijk}$ for the largest remaining size on any triangle,
marked or unmarked. All the inequalities are hardest at that size.
The checker represents sets of subsets by 256-bit integers.

\subsection{The opposite-loop condition}

We first give a condition under which the score bound of
Theorem~\ref{thm:deficit} controls a marked midpoint directly.
Suppose $Q_i>0$ throughout. Then $S_i>0$ and a mark exists since
$\sum_i w_iS_i=\sum_{i<j}w_iw_jh_{ij}$. Fix such a mark $ij$ with the star at $i$.
Let $J$ be the sum of $w_k$ over third vertices $k$ for which the
outgoing masks from $i,j$ to $k$ have sizes three and four in either order.
We claim that $E_{ij}\le0$ if, at each endpoint, the row score
sums to at most zero on almost every accepted internal triple and
\[
 J\le w_i(14/9-2x)_++w_j(5/9-2y).
\]
In particular, suppose every active mask of size at least three faces
some active mask containing a loop. Then $J=0$ and each
direction contributing a positive score omits a common loop. Three masks
omitting that loop and having total size above six admit a triangle,
by testing the $8^3$ ordered choices for each loop.

To prove the claim, put $m_i=\E R_i/S_i\in(0,1]$ and define $m_j$
analogously. Applying
Theorem~\ref{thm:deficit} to $R_i/S_i$ gives
$\delta_i\ge 2m_i(7+m_i+m_i^2)/9$. Also $\delta_i\ge2xm_i$.
For $x\le7/9$ this follows at once. Otherwise the star loop has mass
at least $x$, so $\delta_i\ge2(2x-1)^2$. If $xm_i>(2x-1)^2$, then
$1-m_i<(1-x)(4-1/x)\le3(1-x)$ and
$1-(7+m_i+m_i^2)/9\le(1-m_i)/3$, proving the claim.
Since $S_i=(Q_i+w_i\delta_i)/m_i$, we have
$S_i-Q_i\ge w_i\max(2x,14/9)$ and $S_j-Q_j\ge14w_j/9$.
Since the chosen scores on the mark are $1,0$, \eqref{eq:bincube} gives
\[
 E_{ij}\le 2w_ix+w_j(1+2y)+J-(S_i-Q_i)-(S_j-Q_j)\le0 .
\]
One may check the score condition one direction at a time. In each
direction maximize the sum of the three scores over triangle-free
triples of active masks. It suffices that the weighted sum of these
maxima be nonpositive. If any direction admits no such triple, the
interior has density zero.
Without restrictions $(3,12,7)$ against mask $2$ and $(15,15,0)$ against
$0$ are triangle-free of sizes totaling seven and eight. The profile
$(7,10),(15,0),(7,10)$ in pair order $ij,ik,jk$ attains $l_{ek}=-1$.

\subsection{Equal weights and integer losses}

We now use equal weights, taking $w_i=1$. We allow a small error
in the vertex and midpoint tests so that the same argument will apply
to perturbations of the weights and biases. Write $p_i$ for the marked
degree, $q_i=\sum_{j\ne i}q_{ij}$,
$H_i=p_i-q_i$ and $F_i=H_i-S_i=\sum_{j\ne i}r_{ji}$.
Suppose $Q_i>-\varepsilon$ and $E_{ij}>-4\varepsilon$ throughout,
where $\varepsilon=10^{-7}$. Then $S_i\ge0$ by integrality. On a mark $e=ij$,
\eqref{eq:binmid} and \eqref{eq:binends} give
$-4\varepsilon<E_{ij}\le2+1/3-7/8-F_i-F_j-\sum_{k\notin e} b_{ek}$,
restoring the mark in both $H$ sums. Rounding the integer loss and
using $r_{ij}+r_{ji}=1$ gives
\begin{equation}\label{eq:binmark}
 F_i+F_j+\sum_{k\notin e} b_{ek}\le1
 \quad\Longleftrightarrow\quad \sum_{k\notin e} l_{ek}\le0 .
\end{equation}

\subsection{Matching and induced paths}\label{sec:matching}

Assume now that $L>1/2$, still with equal weights and fair bits.
Then every $S_i\ge1$ and \eqref{eq:binmark} holds. We will sum its
losses over a maximal matching. The interaction of two matching edges
can contribute negatively only in the configuration shown in
Figure~\ref{fig:path}, up to the placement and orientation of the
unmarked pairs.

\begin{lemma}[Two disjoint marks]\label{lem:four}
For disjoint marks $e,f$ put
$L_{ef}=\sum_{k\in f}l_{ek}+\sum_{k\in e}l_{fk}$. Then $L_{ef}\ge-1$.
If $L_{ef}<0$, their endpoints induce a $P_4$. The four pairs between
$e$ and $f$ consist of one further mark, two full masks against empty
masks and one mutually empty pair.
\end{lemma}
\begin{figure}[htbp]
\begin{drawing}{122}
  {\color{inkblue}\linethickness{1.8pt}
    \figline{42,21}{0,1}{80}\figline{202,21}{0,1}{80}
    \figtext{30}{61}{$e$}\figtext{214}{61}{$f$}}%
  {\color{deepteal}\linethickness{1.8pt}
    \figline{42,101}{1,0}{160}
    \figtext{122}{112}{extra mark}}%
  {\color{slate}\linethickness{.7pt}
    \multiput(42,21)(8,0){20}{\line(1,0){5}}%
    \figtext{122}{9}{mutually empty}}%
  {\color{rust}\put(48,24){\vector(2,1){148}}%
    \put(196,24){\vector(-2,1){148}}}%
  \figdot{42}{21}{5}\figdot{42}{101}{5}\figdot{202}{101}{5}\figdot{202}{21}{5}
  \figtext{31}{15}{$a$}\figtext{31}{107}{$b$}
  \figtext{213}{107}{$c$}\figtext{213}{15}{$d$}
  {\color{wash}\linethickness{.6pt}\figline{236,7}{0,1}{108}}%
  \fighead{353}{108}{The six pairs when $L_{ef}<0$}
  {\color{inkblue}\linethickness{1.8pt}\figline{259,84}{1,0}{25}}%
  {\color{deepteal}\linethickness{1.8pt}\figline{259,62}{1,0}{25}}%
  {\color{rust}\put(259,40){\vector(1,0){25}}}%
  {\color{slate}\linethickness{.7pt}\multiput(259,18)(7,0){4}{\line(1,0){4}}}%
  \put(296,84){\makebox(0,0)[l]{Two matching edges $e=ab$, $f=cd$}}%
  \put(296,62){\makebox(0,0)[l]{One further mark $bc$}}%
  \put(296,40){\makebox(0,0)[l]{Two full masks facing empty masks}}%
  \put(296,18){\makebox(0,0)[l]{One pair of empty masks}}%
\end{drawing}
\caption{One surviving arrangement in Lemma~\ref{lem:four}.
Arrows point from full to empty masks. The three thick edges are the
only marks and form the induced path $a,b,c,d$.}
\label{fig:path}
\end{figure}

\begin{proof}
Order each mark with its star first. For each pair joining the
two marks, retain its type
$(r_{ij},r_{ji})$, with reversal denoted by a prime. There are 17 types.
Take the minimum $T(x,y)$ of $l_{ek}$ over the four possible ordered
marks, masks of types $x,y$ from its endpoints to $k$, and admissible
cubes. For the four cross types $a,b,c,d$ in row order from $e$ to $f$,
a lower bound on $L_{ef}$ is
\[
 T(a,c)+T(b,d)+T(a',b')+T(c',d').
\]
Of $17^4=83521$ sums only 52 are negative, with terms $-1,0,0,0$ in
some order. Strict negativity requires equality in every term.
In particular each of the four cubes must have maximum size, since
losing even one point adds one to the loss.

This reduces the four-vertex check to the 52 patterns just found.
Expand each pattern by choosing both
ordered marks independently and every compatible mask pair of each
specified type. For each face make a graph on the eight bit triples,
joining the forbidden pairs from the doubled-vertex test, including
loops. List all largest independent sets by branching on omission
or inclusion of the first remaining point. Inclusion deletes its
neighbors and is forbidden at a loop. Keep both lists in a tie.
Of $6656$ assignments, $2304$ still have negative loss, giving $2560$
tuples of largest cubes. For each tuple project every one of the $64$
edge words onto its four faces. Reject the tuple if a word belongs
on all four faces, since fair bits give it positive probability.
Exactly $640$ tuples in $12$ ordered type patterns survive. In each
the four cross pairs have the asserted form. The extra mark joins one
end of each of the two original marks, giving the induced path.
\end{proof}

\paragraph{Summing over a maximal matching.}
Take a maximal matching of $m$ marks with covered set $C$ and uncovered
set $U$ of size $u$. It cannot be perfect, since then
$M\le\sum_i S_i=\sum_i F_i\le m$ by \eqref{eq:binmark} and $b_{ek}\ge0$.
Put $S_U=\sum_{i\in U}S_i$, $q_U=-\sum_{i<j\in U}h_{ij}\ge0$ and let
$B$ count unordered pairs of matching edges with $L_{ef}<0$. Then
\begin{equation}\label{eq:binmatch}
 u+q_U\le S_U+q_U=\sum_{k\in U,i\in C}r_{ki}
 \le\sum_e\sum_{k\in U}l_{ek}\le-\sum_{e<f}L_{ef}\le B .
\end{equation}
The equality in \eqref{eq:binmatch} holds because $U$ spans no mark. For the first
upper bound, sum $l_{ek}=b_{ek}+r_{ki}+r_{kj}$ over matching edges
$e=ij$ and use $b_{ek}\ge0$. Summing \eqref{eq:binmark} over these
edges counts the contributions within $C$ in pairs, one $L_{ef}$ for
each $e<f$. Lemma~\ref{lem:four} gives the last inequality. Thus $B>0$
and the marked graph contains an
induced path. In particular an improvement also requires both a full
mask and a mutually empty pair.

\paragraph{At least $2B$ triangles with a single mark.}
Now sum \eqref{eq:binmark} in its loss form over \emph{all} marks
and group the terms by triangles. This counts the loss of the extra
mark as well as that of the matching edge. A triangle with at least two
marks has nonnegative total
loss. Indeed a term $-1$ requires cube size two and outgoing sizes three
and four. The full mask faces an empty one, so there can be only one
further mark and on it the loss is at least $4-2-1+2=3$.
In a triangle with just one mark a negative term is $-1$ and requires
an unmarked star opposite a mask of size at most one. Testing
the $4\cdot113^2$ profiles with the distinguished mark star first
gives 64 such negative profiles at maximum cube size. A smaller cube
only increases each term.

Each of the $B$ pairs supplies a triangle with a negative term on a
matching edge. Its size-three outgoing mask must lie on the extra
mark by Lemma~\ref{lem:four}. These two-mark triangles are distinct,
since the matching edge and the mate of the third vertex identify the
pair. Writing $N_1^-$ for the number of negative single-mark triangles,
we obtain
\[
 0\ge\sum_{e\ {\rm marked}}\sum_{k\notin e}l_{ek}\ge2B-N_1^- .
\]
Hence $N_1^-\ge2B>0$. Either selection criterion in
Theorem~\ref{thm:binary} therefore gives
$\min_\nu\nu^TD\nu\le L\le1/2$ for every $M\ge2$.

\subsection{Up to eighteen equal parts and perturbations}

We now sum the marked inequalities by vertex. At each vertex we need only the marked degree, the total magnitude
of the negative scores and the chosen row score. Through eighteen parts there are few enough such
profiles to compare them all exactly. We first do this for positive
scores, then show how to handle the zero scores that can arise under
a small perturbation.

\paragraph{Degree certificate.}
Put $Z_i=\sum_{j\ne i}f_{ij}$ and $A_i=2(M-1-p_i)+S_i$. Then
\[
 Z_i\le U_i=\min\big\{\lfloor A_i/4\rfloor+
 \tfrac14\ind_{A_i\equiv3\bmod4},\, M-1-p_i-q_i/4\big\}.
\]
Indeed $A_i$ counts unmarked outgoing sizes plus nonnegative marked
scores. With $z$ unmarked full masks this gives
$Z_i\le z+\lfloor(A_i-4z)/3\rfloor/4$, maximized at $\lfloor A_i/4\rfloor$.
Also $4f_{ij}\le4+h_{ij}$ on unmarked pairs by compatibility.

For each negative pair $jk$, summing \eqref{eq:bincube} over marks incident
to $j$ or $k$ charges at least $q_{jk}(p_j-Z_k+p_k-Z_j)/4$ to the
sum of the $b_{ek}$. Both charges are included when a triangle has two negative
pairs. Summing \eqref{eq:binmark} over marks therefore gives
\[
 \sum_i B_i\le0,\qquad B_i=p_i(F_i-1/2)+q_i(p_i-U_i)/4 .
\]
One can replace the last term of $B_i$ by $q_i(p_i-(M-2)/2)/2$. A negative $jk$ has
at least $p_j+p_k-(M-2)$ common marked neighbors, each costing two
units on the two marks, and $q_{jk}\le4$.

\noindent\textit{Comparing the profiles at the ends of a mark.}\enspace
We use the first bound. For $2\le M\le18$ set
$(c,\lambda)=(-2/213,28/213)$. Enumerate the integer profiles
$0\le p\le M-1$, $0\le q\le4(M-1-p)$, $1\le S\le2(M-1)-p$.
These include every positive score since a mark contributes at most one.
By \eqref{eq:binmark} and the nonnegativity of $b_{ek}$,
the values of $F$ at the two ends of a mark sum to at most one.
Dropping subscripts, take
\[
 V(F)=\max_{p>0,\ p-q-S=F}(H-2S-c-\lambda B)/p .
\]
For $p=0$ we check the numerator separately and find that it is
negative. For the remaining profiles exact comparison gives
$V(F)+V(F')\le0$ whenever $F+F'\le1$. The checker takes each maximum
by a single pass and tests every pair of achieved $F$ values.
If $S=0$ and $p=0$, then
$H-2S=-q\le\lambda B$ since $U\le8$. Thus if zero scores have no marks,
summing first over vertices and then over marked incidences gives
\[
 0=\sum_i(H_i-2S_i)\le c\,|\{i:S_i>0\}|+\lambda\sum_i B_i+
 \sum_{ij\ {\rm marked}}(V(F_i)+V(F_j)) .
\]
The left side is zero because $\sum_i F_i=\sum_i S_i$. On the right
the last two terms are nonpositive and $c<0$, so no score can be
positive. In particular this proves $L\le1/2$
at equal weights with fair bits, since otherwise all scores are positive.
For the common-neighbor bound the same positive-score check works
in the cases $2\le M\le5$, $M=6$, $M=7$, $M=8$, respectively, with $(c,\lambda)$ equal to
$(-30,28)/53$, $(-2,1)/4$, $(-6,4)/13$, $(-30,11)/75$.
In each case these constants bound the profile objective under
strict improvement.

\paragraph{Two estimates for nearly extremal interiors.}
In a single direction, even when every reverse mask is empty, we claim
\begin{equation}\label{eq:binstable}
 \delta_i\ge (x_+)^2/12,\qquad
 \delta_i\ge u/100\quad\text{if } x\ge-1/50
 \text{ and a star of mass }u\text{ faces an active strip}.
\end{equation}
Let $z,p,g,f$ now be the masses of masks of sizes zero, one, two and
at least three. For $x\ge0$ we first show $6a_H\le3-x$ for a full
mask if present, otherwise for any active size-three mask $H$.
For a full $H$ the permutation caps with nonempty companions of
unordered sizes $(1,1),(1,2),(2,2)$ are $4,3,2$, respectively, and zero
otherwise. For size three without a full mask the list is
$(1,1),(1,2),(1,3),(2,2)$ with caps $4,4,3,3$, the last reduced to
two for a star, and all other nonempty cases zero.
These upper bounds follow by testing all $16^3$ mask triples as in
Lemma~\ref{lem:binstar}, counting labeled permutations.

For full $H$, $2f\ge x+p+2z$, so $g+p\le1-2z-x/2-p/2$ and
\[
 6a_H\le4(2z-z^2)+2(g+p)(g+2p)
 \le4(2z-z^2)+2(1-2z-x/2)^2\le3-x .
\]
The middle bound increases up to $z=(1-x/2)/2$, where it is
$3-x-x^2/4$. Without a full mask $f=x+p+2z$, $g=1-x-2p-3z$, and
$6a_H\le K=4(2z-z^2)+4p^2+8pg+6pf+3g^2$.
Both $K$ and the star bound $K-g^2$ are convex in $p$. At $g=0$
both give $5/2-x^2/2-2x+z^2/2-z$. At $p=0$ both are convex in $z$,
with values $3(1-x)^2,2(1-x)^2$ at zero and common value
$4(2z-z^2)$ at $z=(1-x)/3$. There $3-x-4(2z-z^2)=(4x^2+7x+7)/9$.
Thus $K\le3-x$ and $K-g^2\le5/2$.

\noindent\textit{Reweighting a large mask.}\enspace
Given original $x_0>0$, maximize as in \eqref{eq:binvar} with
$\lambda=x_0/24$. If the maximum exceeds half then $x>0$ there, so
one of the above masks is active and
$3-x\ge6a_H>3-2\lambda(r(H)+2x)\ge3-12\lambda$.
Thus the maximum is at most $1/2+12\lambda^2$, giving
$\delta_i\ge4\lambda(x_0-12\lambda)=x_0^2/12$.

\noindent\textit{A star facing a strip.}\enspace
Here no full mask occurs. If $-1/50\le x<0$,
mix in mass $-x/(1-x)\le1/50$ of the star to reach zero. Coupling
the companions changes the expected cap by at most $8/50$. Thus
$a_H\le(5/2+8/50)/6<9/20$. Downweight the star by a factor $1-\alpha$,
$\alpha=1/32$. By a union bound on deleted slots and the internal
bound after normalization,
$a-3\alpha u a_H\le(1-\alpha u)^3/2$. This gives
$\delta_i\ge4u(3\alpha/20-3\alpha^2/2)\ge u/100$.

\paragraph{Zero scores.}
Suppose $2\le M\le18$, $2\sum_i|M\mu_i-1|+12M\tau\le\varepsilon$
and all original tests exceed half. Changing to equal weights and
fair bits preserves null events. Each entry of $D$ changes by at most
$\sum_i|\mu_i-1/M|/2+3\tau$ by total variation and coupling at most
three bits. Thus the preceding bounds on $Q_i,E_{ij}$ hold.

To apply the degree certificate it suffices to choose maximizing
cells so that no mark meets a row of score zero. If $S_i=0$ then
$\delta_i<\varepsilon$. Every $x_{ij}<1/900$ by
\eqref{eq:binstable}, and $x_{ij}>-1/50$ by summing the other at most
16 means. Every loop mass is at most $1/2+\sqrt{\varepsilon/8}<0.51$.
Thus $i$ cannot face a star, which would give $x_{ij}\le0.51-1$.
We can also avoid selecting a star against any active strip. At most
one such star per neighbor is possible, of mass below $100\varepsilon$.
Nonmaximizing cells have mass below $\varepsilon$ by integrality and
$\E R_i>-\varepsilon$. The excluded mass is below $1701\varepsilon<1$.
The degree certificate now forces every score to vanish.

It remains to exclude the case in which all scores vanish.
No star can then occur, and any mask with both loops would force
reverse mean $-2$. Hence each direction has mass above $49/50$ on
size two. Choose a simultaneous size-two cell at each part by the union
bound. Compatible size-two masks are strips or the off-diagonal mask
$6$, and two copies of $6$ are incompatible. On each pair some side
therefore has only strips at size two. Both loop centers occur by the
loop bound, making the other side loopless. Orient from the loopless
side, whose mixed density is at most half for any bias.
For all $4^3$ strip choices the checker tests all eight orientations
in coordinates $ij,ik,jk$, with $6$ at each tail. The cube size is at
most four, and at most two on a cycle. A directed triangle thus gives
$E_{ij}\le-2$ on its edges by \eqref{eq:binmid}, since $Q_i,x_{ij}\le0$.
Otherwise the tournament is transitive and its source has original
diagonal at most half, again impossible.

\paragraph{Why the degree argument stops at eighteen.}
At nineteen parts the profile inequalities alone admit a spurious
solution. To see this, allow distributions on the positive-score
profiles above with
$\E B\le0$ and marked incidences paired subject to $F+F'\le1$.
At $M=19$ the same maximum test with $(c,\lambda)=(46/813,100/813)$
bounds $\E(H-2S)$ by $46/813$. Equality holds for the profiles
$(p,H,S)=(4,4,1),(8,-1,1),(10,-6,1)$ with multiplicities $551,208,54$.
Their $B$ values are $10,-53/4,-51$, and $551\cdot4=208\cdot8+54\cdot10$.

The first type cannot pair with itself, so every mark at the second
type meets the first and has $F+F'=1$. This is impossible with actual
incidences. Take a negative neighbor $k$ of a second-type vertex.
All eight marks there have zero $b$ throughout by \eqref{eq:binmark},
forcing $f_{ki}=1$ at their eight other ends $i$ by \eqref{eq:bincube}.
Yet $k$ has the second or third type, with $U_k\le5$.

\subsection{Unequal weights and biased bits}

With unequal weights the losses need no longer be integers. We use weighted
averages instead. The diagonal average alone
suffices for the first bound, and the next two arguments use marked
midpoints and cyclic orientations, respectively.

\paragraph{A diagonal test for arbitrary alphabets.}
Put $s=\sum_i\mu_i^2$ and $A=\sum_i\mu_i\bar d_{ii}$. Without any
restriction on the cross spaces or laws, Theorem~\ref{thm:frontier} gives
\[
 \min_i\bar d_{ii}\le A
 =\sum_i\mu_i^2a_i+\sum_{i<j}\mu_i\mu_j(t_{ij}+t_{ji})
 \le\sum_i\mu_i^2a_i+\tfrac58(1-s).
\]
Thus $\sum_i\mu_i^2a_i\le(5s-1)/8$ suffices for a diagonal at most half.
In particular this covers empty interiors for $s\ge1/5$ and
$a_i\le1/4$ for $M=3$ since $s\ge1/3$.

\paragraph{Small interiors with nearly fair bits.}
Start with fair bits and take $w_i=\mu_i$. In $p_i,q_i,H_i$ count
each neighbor $j$ with weight $\mu_j$. Put
$s=\sum\mu_i^2$, $t=\sum\mu_i^3$, $E=\sum\mu_i^2\delta_i$,
$T=\sum\mu_iS_i$ and $P=\sum\mu_i p_i$. For $b\ge0$, $L>1/2-b$ implies
\begin{equation}\label{eq:binmom}
 E-4b<T\le(1-s)/2,\qquad 2E<1/4+3s/2+9t/4+20b .
\end{equation}
Indeed $S_i\ge Q_i+\mu_i\delta_i>\mu_i\delta_i-4b$ and
$2T=\sum\mu_i H_i\le P\le1-s$. On a mark, \eqref{eq:binmid} and
$b_{ek}\ge0$ give
$H_i+H_j<3(\mu_i+\mu_j)+S_i-\mu_i\delta_i+S_j-\mu_j\delta_j+16b$.
Multiply by $\mu_i\mu_j$ and sum over marks. Using $p_i\le1$ on
the nonnegative terms $q_i$ and $S_i-\mu_i\delta_i+4b$ gives
\[
 \sum_i\mu_i p_i^2-P+2T\le\sum_i\mu_i p_iH_i
 \le3\sum_i\mu_i^2p_i+T-E+4b+8bP .
\]
Now use $T>E-4b$, $4b+8bP\le16b$ and complete squares in $p_i$
to get \eqref{eq:binmom}.

For $M\le8$, $a_i\le1/128$ and $b=1/1024$ we have $E\ge ds$,
$d=2-4/128$. By Cauchy and the first bound $1/8\le s<1/4$, so $\mu_i<1/2$.
Then $t-s^2\le\sum_i\mu_i(\mu_i-1/M)^2\le(s-1/8)/2$.
But $(2d-3/2)s-1/4-9(s^2+(s-1/8)/2)/4\ge20b$ by concavity and
substitution at both endpoints. This contradicts the second bound.
Thus $L\le1/2-b$, giving $L\le1/2$ also for $\tau\le1/3072$ by coupling.

\paragraph{Opposite loop majorities.}
Suppose the two bits point to opposite ends of each pair, each towards
an endpoint with loop mass above half. Write $p_{ij}\in(0,1)$ for the
probability of pointing to $i$ and $p_{ii}=1/2$. Only cyclic transversals
can be accepted by the loop sum bound. With probabilities $p,q,r$ along
one cycle this gives $h_{ijk}\le pqr+(1-p)(1-q)(1-r)$, hence $1/4$
for fair bits. Also $t_{ij}\le1-(1-p_{ij})^2$ by the missing loop.

Draw three parts independently with law $\mu$, orienting pairs
independently given the parts. Put $u_i=\sum_j\mu_jp_{ij}-1/2$.
Then $\sum_i\mu_i u_i=0$. Counting the unique sink of a noncycle gives
cycle probability $1/4-3\sum_i\mu_i u_i^2$. Conditional on $iij$ it is
$p_{ij}(1-p_{ij})$, and on $iii$ it is $1/4$. Correcting these terms gives
\[
\begin{aligned}
 G=\mu^TD\mu
 &\le 1/4-3\sum_i\mu_i u_i^2+
 3\sum_i\mu_i^2(1/2+u_i-\mu_i/2)+\sum_i\mu_i^3(a_i-1/4)\\
 &\le 1/4+3s/2-3s^2/4-t+\sum_i\mu_i^3a_i
 \le 1/2+(1-s)(5s-1)/4 .
\end{aligned}
\]
For the second line, complete squares using $\sum\mu_i^2u_i=\sum\mu_i(\mu_i-s)u_i$,
then use $t\ge s^2$ and $a_i\le1/2$. This suffices for $s\le1/5$.

Together with the unconditional diagonal test this covers empty interiors
for all $M$ under opposite loop majorities. This completes the proof of
Theorem~\ref{thm:binary}.

\subsection{Two failures of averaging}

Alongside the diagonal average $A=\sum_i\mu_i\bar d_{ii}$ and the
overall average $G=\mu^TD\mu$, consider the average on cross pairs
$X=\sum_{i\ne j}\mu_i\mu_j\bar d_{ij}/(1-s)$. No fixed convex combination
of $A$ with $X$, or of $A$ with
$G$, is bounded by half for all palettes.
All examples use fair bits. The checker tests all multisets of four parts
and all assignments
of the six bits, then averages the rules directly.

\paragraph{A gain on every diagonal.}
On seven equal parts orient $i$ towards $j$ for $j-i=1,2,3\bmod7$.
Use empty interiors and masks $(7,10)$ in tail-first order.
Point bit zero to the tail and one to the head, accepting exactly cyclic
transversals. Two cycles agreeing on the opposite edge require identical
incident bits, one pointing away from the doubled vertex, so one needed
loop fails. The rectangle test holds and four distinct parts cannot
give four cycles. This attains $h_{ijk}=1/4$ and gives every diagonal
$3(3/4+1/2)/7=15/28$ and every cross entry $(3/4+1/2+5/4)/7=5/14$.
Here $G=75/196$. The cross entry averages over bits and positions.
For a fixed bit $b$ the rates $9/28$ and $11/28$ condition also on
which slot of the head's strip the existing bit occupies relative to
a third vertex in the head part. If a fraction $z$ of that part
precedes the head vertex, the bit occupies the second slot with
probability $z$. Mask $10$ tests just that slot. Thus the rate is
\[
 \frac{1-b/2+(1-z)/2+zb+5/4}{7}
 =\begin{cases}(11-2z)/28 & b=0,\\ (9+2z)/28 & b=1.\end{cases}
\]

\paragraph{Changing the scale of the gain.}
Give these seven parts total mass $e\in(0,1)$ and prepend two parts of
mass $(1-e)/2$ each. On any triple meeting the prefix use R\"odl's rule
that the first vertex sees distinct bits. Such triples have density half,
and the first vertex of any four meeting the prefix rules out a
tetrahedron by pigeonholing. Thus $s=(1-e)^2/2+e^2/7$ and
\[
 A-1/2=e^2/28,\qquad G-1/2=-23e^3/196,\qquad
 (1-s)(X-1/2)=-6e^3/49 .
\]
Indeed each suffix diagonal has excess $e/28$, the global excess
is multiplied by $e^3$, and $G=\sum_i\mu_i^2\bar d_{ii}+(1-s)X$.
The diagonal gain is quadratic in $e$, whereas both losses are cubic.
At $e=1/10$ the means $(A+X)/2,(A+G)/2$ are
$775717/1551200$ and $196047/392000$. As $e\downarrow0$
every positive fixed coefficient of $A$ fails. For coefficient zero
take three equal parts with empty interiors, full forward and empty
reverse rules on a three-cycle and all transversals. A repeated part
cannot have two distinct outneighbors, and $A=1/3,X=2/3,G=5/9$.
The prefix example itself has prefix diagonals exactly half.

\subsection{A 27-block example that fails the transversal test}
Why does the matching proof check all four faces together? The
following masks and cubes pass the rectangle and doubled-vertex tests
with positive scores and satisfy every marked inequality. Yet four
distinct blocks force a tetrahedron, and removing enough cube points
to prevent it costs more than the marked inequalities allow.

\paragraph{The table.}
Use intervals $N_g,P_g$ for the eleven groups
$g=A,C,B_1,B_2,B_3,B_4,R_0,\ldots,R_4$ in that order.
All $N_g$ have length 200 except $N_A$ of length 900. The $P_g$ lengths are
\[
 20899,\ 20201,\ 4197,\ 4209,\ 4191,\ 4203,\ 1000,\ 1000,\ 1000,\ 1000,\ 1000 .
\]
Add $U_0,\ldots,U_4$ of length 15 each in index order, and normalize
by total length $D_0=65875$. Orient collections $A,B,C$ cyclically in
that order. Within $B$ orient indices modulo five by differences one
and two, index zero comprising all $R_s$. Use the same orientation
among the $R_s$.

Give the masks in the order of the named blocks, reversing entries
on reversal. Use $(0,0)$ within $N_g$, $(7,10)$ from $N_g$ to $P_g$,
and $(6,10)$ in increasing point order within each $P_g$ and throughout
the union of the $U_s$. From group $g$ to group $t$ along the orientation
use the matrix in $N,P$ order
\[
 \begin{pmatrix}(0,15)&(15,0)\\(15,0)&(0,15)\end{pmatrix}.
\]
From $A$ to $B_1$ replace the first row by $(7,0),(0,0)$.
From group blocks to $U_s$ use $(6,10)$ except for $(0,15)$ from
$N_A,N_{R_s}$ and $(15,0)$ from $P_{R_s}$. On triangles with a mark
use a largest admissible cube, breaking ties by least binary encoding
in increasing point order. This measurable choice serves every mark
on the triangle since permuting coordinates preserves admissibility.
Use empty cubes elsewhere.

\paragraph{Scores and slack.}
The checker sums over the 27 possible third blocks, testing every
relative order within repeated blocks. Before normalization the scores
on the $N_g$ are $2759,19799,195,3807,3789,3801$ and five copies of
$598$. Each $P_g$ scores $2$ and each $U_s$ scores $200$. The normalized
mean is $380004/173580625$. The only marks join $N_g$ to $P_g$.
Thus the marked graph is a disjoint union of complete bipartite graphs
and isolated vertices. It has no induced $P_4$. The missing constraint
in this local construction is the four-face test in Lemma~\ref{lem:four}.

Only two of the ten mask profiles at marks have nonzero $l$.
On an $A$ mark the third point in $N_{B_1}$ contributes $-1$ and in any
$U_s$ contributes $2$. The integral is $(-200+2\cdot75)/D_0=-50/D_0$
on $A$ marks and zero elsewhere. For any positive integer $t$, replace
each interval of length $w$ by $tw$ vertices in order, giving $M=65875t$.
Omitting self-pairs gives
scores multiplied by $t$ with two added at $N_g$. The omitted endpoint
terms have $l=0$, so the left side of \eqref{eq:binmark} is $1-50t$
on $A$ marks and one elsewhere.

\paragraph{Four blocks rule out a repair.}
Choose $a,b,c,d$ respectively in $N_A,P_A,N_{B_1},P_{B_1}$.
In order $ab,ac,ad,bc,bd,cd$ the mask pairs are
\[
 (7,10),\ (7,0),\ (0,0),\ (15,0),\ (0,15),\ (7,10).
\]
The unique largest cubes on $abc,abd,acd,bcd$ are encoded by
$12,255,255,85$ (bit $4x+2y+z$ for the three edges in lexicographic
order). They have sizes $2,8,8,4$. The first fixes the bits on $ab,ac$ to
$0,1$ and the last fixes $cd$
to $0$. The other three bits are free. Exactly eight of the 64 words,
including \texttt{010000}, complete a transversal tetrahedron.

We show that there is too little slack to break all eight completions.
Keep the masks and lengths fixed. Reducing any cube increases the
loss at each incident mark by its size deficit. The mark $cd$ has
zero slack even with largest cubes. Thus $acd,bcd$ must both remain
maximal almost everywhere. By Fubini, for almost every fixed $ab$
this holds for almost every $(c,d)$. If $abc$ and $abd$ each remain
maximal on positive-measure sets of $c$ and $d$, their product gives
a positive measure of forbidden quadruples in that section. Hence
for almost every $ab$ one of those cubes loses at least one point
almost everywhere on its third block. This costs at least
$\min(200,4197)=200$ before normalization, exceeding the slack $50$
at $ab$. In the finite copies the same count gives $200t>50t$ with
zero slack at $cd$. No admissible repair preserves the marked inequalities.

\paragraph{Reweighting the displayed mask table.}
Let positive block lengths $w_k$ sum to $W$. The following bound
applies to this fixed table, or to palettes in which the displayed
cells remain row maximizers at the new weights. Reweighting may change
the maximizing cells.
For each unordered block pair, including repetitions at distinct points,
put
\[
 c_{ij,k}=r_{ik}+r_{jk}+N_{ijk}-4,\qquad V_{ij}=\sum_k w_k c_{ij,k}.
\]
Each maximum size is independent of the possible within-block orders.
Thus $V_{ij}/(16W)$ bounds the continuum midpoint excess from above,
by the integral form of \eqref{eq:binmid} with $Q_i\le S_i$ and no
endpoint atoms. Of the 378 rows at the given lengths, 284 are negative,
including $V_{P_A P_A}=-88896$ and the minimum $V_{N_{R_0}N_{R_1}}=-250804$.
For the latter row, the third blocks have total lengths
$63400,2075,400$ at cube sizes $0,4,8$, respectively.
In the finite copies \eqref{eq:binmid} gives $E_{ij}\le2-88896t$ and
$E_{ij}\le4-250804t$ respectively, using the omitted endpoint terms.

Four unmarked pairs suffice for a bound uniform in the lengths.
The rows for
\[
 (N_A,N_{R_2}),\quad(N_A,P_{R_2}),\quad(N_{B_1},P_{B_4}),\quad(N_{R_2},N_{R_4})
\]
have column sums at most $-4$, giving some midpoint at most $7/16$.
For positive integer lengths and $M=W$ equal parts, a selected full mask
forces every reverse mask empty, so $x_{ij}+x_{ji}\le0$ on these pairs.
Deleting the two endpoints in \eqref{eq:binmid} adds at most
$8-N_{iji}-N_{ijj}-r_{ii}-r_{jj}$ to $V_{ij}$, where repeated indices
denote distinct points of the block. These corrections are $4,2,6,4$.
Thus some finite midpoint is at most $7/16+1/(4M)<1/2$.

\paragraph{Optimizing the linear estimates.}
For the displayed mask table the sharp continuum upper bound on the
minimum of these linear midpoint estimates is $51057/133003$.
Indeed the checker supplies integer weights of total $1330030$ on
19 unmarked rows whose normalized column sums are all at most
$v=-247112/133003$. Conversely its nonnegative column weights of total
$1197027$ give every normalized row at least $v$. Both comparisons are
direct integer dot products after clearing denominators. Mixing the
column distribution with arbitrarily little uniform mass proves
$\sup_{w>0}\min_{ij} V_{ij}/W=v$ by continuity, giving $1/2+v/16$.
Sharpness concerns these linear bounds alone. Sufficiency of the
unmarked tests together with the marked ones remains open.

\section{Relation to the unrestricted codegree problem}\label{sec:5}

The proofs above use several faces with the same pattern of part
indices. We first explain why a known extraction result does not give
the rectangle test for those faces. We then remove repeated indices
altogether. Sampling the pair colors shows that the resulting
asymptotic problem is equivalent to the ordinary codegree problem,
even with two colors.

\paragraph{The order restriction in palette extraction.}
Dai, Gan, Han and Hu~\cite[\S3, Lemma~3.1]{DGHH} extract palettes
allowing two-class edges subject to a common order in which the first
vertex of each such edge lies in its repeated class. In a $2+2$
tetrahedron, take the earliest vertex together with both vertices of
the opposite class. That vertex belongs to the singleton class of this
face, so the extraction gives no rectangle constraint
\eqref{eq:rectangle} for this split.

\subsection{Distinct indices}

We now test the codegree at each supported color of a pair, in
contrast to the pair means in Section~\ref{sec:1}. On $m\ge4$ indices
give each pair $e$ an independent color $X_e$ and
each triple $T$ its own Boolean predicate $P_T$ on its three pair colors.
Require that no coloring of a four-set by supported colors accepts all
four faces. The minimum we consider is
\[
 \alpha=\min_{e,c}\frac1{m-2}\sum_{T\supset e}\Pr(P_T=1\mid X_e=c),
\]
where $c$ ranges over colors of positive mass. Write
$\gamma^{\rm red}(m,C)$ for the maximum with $C$ equiprobable colors
per pair and $g_m=\operatorname{ex}_2(m,K_4^{(3)})/(m-2)$.

\begin{proposition}[Sampling the pair colors]\label{prop:distinct}
For every $C\ge1$,
\[
 g_m\le\gamma^{\rm red}(m,C)\le g_m+\sqrt{\frac{\log m}{m-2}}.
\]
Both bounds also hold for the supremum over arbitrary laws on at most
$C$ colors per pair.
\end{proposition}
\begin{proof}
For the lower bound, constant predicates encode any ordinary
tetrahedron-free $3$-graph. For the upper bound, sample all the colors.
Once we condition on $X_e$, distinct extensions of $e$ use disjoint
sets of fresh pair colors. The codegree of $e$ is therefore a sum
of $m-2$ independent indicators with total mean at least
$(m-2)\alpha$. A sum of $h$ independent indicators has either one-sided
tail at distance $u$ bounded by $\exp(-2u^2/h)$. Indeed the log moment
generating function of each centered summand has second derivative at
most $1/4$, a Bernoulli variance under exponential tilting. Integration
twice and exponential Markov at parameter $\pm4u/h$ give the bound.
With $u=\sqrt{(m-2)\log m}$ the union bound costs at most
$\binom m2m^{-2}<1$. Thus some sample has all codegrees at least $(m-2)\alpha-u$.
Every sample is tetrahedron-free, which proves the upper bound.
\end{proof}

In particular $\lim_{m\to\infty}\gamma^{\rm red}(m,2)=\gamma(\tet)$.
The error term is independent of the alphabet size.

\subsection{Open conjectures}

\begin{conjecture}[Measurable two-part product inequality]
For any two-part palette in our model with $t,s>1/2$,
\[
 (1/2-a)(1/2-b)\ge(t-1/2)(s-1/2)
\]
without a restriction on the cross space.
\end{conjecture}

A sufficient statement is \eqref{eq:two-cap} with $c=1$ and the reversal
correction, for finite families of masks on arbitrary probability spaces.
Here a witness means positivity of
\[
 \int G(x,z)\left(\int F(x,y)L(y,z)\,dy\right)dx\,dz .
\]
To see why this finite statement suffices, independently sample
$N$ internal colors per side, give their
indices uniform mass and reject internal words with repeated indices.
All opposite pairs and all surviving internal words obey their respective
exclusions almost surely by Fubini. In an internal tetrahedron only
opposite edges can share an index, and each of the eight possible
patterns is excluded by the section argument in Section~\ref{sec:2}.

The empirical mixed means converge in probability. The internal means
have expectations $(1-1/N)(1-2/N)$ times the original ones and variance
at most $9/N$, by counting triples of indices meeting a fixed triple.
Apply the variational proof to these finite families and pass to the limit.

Appendix~\ref{app:variants} proves the expectation bound for a strip
partner and shows why small excess alone does not imply test B.

\begin{conjecture}[Fair binary cross-colors]
For equal parts and fair bits, $L\le1/2$ for every $M$ without a
restriction on the chosen masks.
\end{conjecture}
By Section~\ref{sec:matching}, every maximizing selection in a
counterexample contains an induced $P_4$ and a negative single-mark
triangle. The 27-block table shows why one must test the four
transversals together. Arbitrary part weights pose a further problem
because the integer rounding of the marked inequalities is then unavailable.

\begin{conjecture}[Czygrinow--Nagle~\cite{CN}]
$\gamma(\tet)=1/2$.
\end{conjecture}
Proposition~\ref{prop:distinct} gives an equivalent
asymptotic question even with two uniform colors. In that formulation the
repeated-index constraints used in Sections~\ref{sec:2}--\ref{sec:4}
are absent.

\paragraph{Computational verification.}
The accompanying programs use integer and rational arithmetic.
For Lemma~\ref{lem:two-cap} they rebuild the conflict graphs and
verify signs on every leaf of both simplex subdivisions. For
Lemma~\ref{lem:four} a separate enumeration reconstructs the admissible
cubes directly from their forbidden point pairs and checks the 27-block
obstruction. The verification guide matches the remaining finite
claims, including the appendix tables, to their checks. No external
data or optimization software is needed. The analytic arguments
and the cited uniform density theorem are separate from the computation.

\clearpage
\appendix
\small
\section{Finite comparisons and structural obstructions}\label{sec:appendix}

We begin with the distinct-index problem of Section~\ref{sec:5},
comparing the conditional and averaged minima at small orders.
We then return to two parts and examine three ways to simplify the
codegree problem by imposing flatness, testing fewer pairs or comparing
complement links.

\subsection{Small orders and the distinct-index census}
\begin{proposition}\label{prop:small-census}
The ordinary and fair binary distinct-index optima are as follows.
\[
\begin{array}{lcccccccc}
\toprule
 n&4&5&6&7&8&9&10&11\\ \midrule
 \operatorname{ex}_2(n,\tet)&1&1&2&3&3&4&4&5\\
 \gamma^{\rm red}(n,2)&5/8&7/12&5/8&3/5&\text{--}&\text{--}&\text{--}&\text{--}\\
\bottomrule
\end{array}
\]
\end{proposition}
\begin{proof}
We prove the two rows separately. For the second row the argument
changes at seven vertices, where the ordinary edge bound leaves very
little room for variation in the sampled graph.

\noindent\textit{Ordinary codegrees.}\enspace
For the lower bounds use the cyclic examples in
Section~\ref{app:links} at
$7,9,11$, deleting up to two vertices, each deletion costing at most
one in minimum codegree. At four take three edges.

The ordinary maximum edge counts on four through eight vertices are
$3,7,14,23,36$ by the following enumeration.
Starting with a single triple, adjoin a vertex in every possible way,
rejecting links containing a triangle on an old edge. Retain graphs with
at least $3,6,13,23,36$ edges respectively, identifying copies by taking
the least bit mask over all vertex permutations. These cutoffs suffice
since some vertex deletion from an $n$-vertex graph with $b$ edges
leaves at least $\lceil(n-3)b/n\rceil$ edges.

Let $B$ consist of the missing triples. It meets every four-set and its
maximum pair degree cannot decrease upon adding vertices. At five it
needs at least three triples, two of which share a pair since otherwise
their union has size at least six. At eight it needs at least
$20$ triples, forcing maximum pair degree at least three. Averaging
over deletions gives at least $30$ and $43$ triples at nine and ten.
At ten, maximum pair degree at most three would give vertex degrees
at most $\lfloor27/2\rfloor=13$. Hence $|B|=43$, with nine degrees
$13$ and one $12$. Deleting any two degree-$13$ vertices leaves at least
$20$ triples, so their pair degree is three. Each has pair degree
$26-8\cdot3=2$ with the last vertex, giving $18$ instead of $24$ in
the sum there. Thus the lower bounds on maximum missing pair degree
at $4,5,8,10$ are $1,2,3,4$, proving the first row.

\noindent\textit{Binary witnesses.}\enspace
For the binary lower bounds through six the certificate lists masks in
lexicographic face order. Bit $4a+2b+c$ accepts $(a,b,c)$ in lexicographic
pair order. It tests all $64$ colorings per four-set and counts the
accepted words for each fixed pair and bit, dividing the incident sum
by $4(m-2)$. At seven the ordinary construction suffices.

\noindent\textit{Excluding improvements through six vertices.}\enspace
Through six we can bound even the minimum over pairs after averaging
the bit. An improvement requires incident sums of mask sizes at least
$11,15,21$, respectively, since the denominator is $8(m-2)$.
On four vertices try all
$256^3$ choices of the first three masks. The largest fourth deletes
precisely the words completing four successes. Requiring each other
mask also to be its largest completion gives $41\,504$ maximal ordered
quadruples. Every feasible quadruple is obtained by taking submasks.

Enumerate face sizes in increasing last, middle, then first vertex,
putting a largest face first by relabeling. Reject a pair falling short
even with unassigned sizes eight. Reject a four-set whose assigned sizes
cannot be met even with the others zero, using the maximal quadruples.
For each assigned face keep the possible orbits of its mask under flips
of its three bits, initially all of its size among the $46$ orbits.
On each completed four-set retain only maximal quadruples admitting
submasks of the required sizes in the current orbits in all four slots.
Intersect each list with the orbits so supported and iterate to stability.
Independent flips here can only enlarge the possibilities. This leaves
$0,17,0$ complete size vectors. Trying every surviving labeled mask
face by face and testing all $64$ colorings on each completed four-set
leaves none.

\noindent\textit{Seven vertices and the edge deficit.}\enspace
At seven a strict improvement requires each conditional incident sum
to be at least $13/4$, by integrality in quarters. Hence every incident
size sum is at least $26$. For the sampled edge count $X$,
\[
 0\le L=23-\E X\le 23-\tfrac13\binom72\cdot\tfrac{13}4=\tfrac14.
\]
Call a face nonlinear if its Walsh expansion in the independent signs
$(-1)^{X_e}$ has a term of degree at least two. Otherwise its size is
a multiple of four, as checked on all $256$ masks. A pair on no
nonlinear face thus has incident mass at least $7/2$. Total excess
above $13/4$ is $3(1/4-L)$, so nonlinear faces cover at least $18$ pairs.

Take any family of nonlinear faces sharing no pairs. On each choose a
nonzero term $b_S\chi_S$ of degree at least two, where $\chi_S$ is the
product of the signs on $S$ and $b_S=\E(P_T\chi_S)$. Then
$\sum_S|b_S|\le L$. Indeed multiply $23-X\ge0$ by
$\prod_S(1+\operatorname{sgn}(b_S)\chi_S)$ and take expectations.
Each chosen support belongs to just one face and products of two or
more chosen characters have degree at least four, hence are orthogonal
to $X$. Every $8b_S$ is integral with the parity of the mask size.
An even nonlinear face therefore costs at least $1/4$ and every other
nonlinear face must share a pair with it. This covers at most
$21-\binom42=15$ pairs. The same contradiction holds if $L<1/4$,
since two pair-disjoint nonlinear faces would cost at least $2/8$.

\noindent\textit{Parity of the odd faces.}\enspace
Thus $L=1/4$ and every incident size sum is $26$. The odd faces are
exactly the nonlinear ones and cover each pair evenly. No three are
pair-disjoint. Such families cover at most $12$ pairs, a contradiction.
To check this, choose the $20$ triangles avoiding vertex zero
freely. Each remaining triangle is forced by parity at its opposite
pair. Equivalently take the symmetric difference of the tetrahedron
boundaries obtained by adjoining zero to the chosen triangles. For each
family covering more pairs than the current maximum, test all triples
of members until finding three with disjoint pair sets or exhausting them.
\end{proof}

\subsection{Other color laws and internal restrictions}

For the \emph{averaged} minimum, average over $X_e$ before minimizing
over $e$. We use base $C$ for the masks
and check each construction on all $C^6$ colorings per four-set.

\paragraph{Four and five indices.}
For arbitrary binary laws the conditional optima remain $5/8,7/12$.
At four indices the averaged optimum for any finite alphabet of size at
least two is the root $\rho\in(0,1)$ of $\rho^3+\rho=1$. Three faces
each test a separate pair shared with the fourth face for a bit of
probability $\rho$, and the fourth rejects exactly simultaneous success.
To reduce the upper bound to binary laws, vary one pair law at a time.
The two affected face masses lie in the convex hull of their conditional
vectors. Increase the coordinates weakly until reaching a boundary
edge or vertex. We can represent the resulting point using at most
two vertices of the hull. This preserves all previous lower bounds on
face masses, though it can change conditional minima.

For each maximal binary quadruple, up to vertex permutations and bit
flips, bisect boxes of six probabilities.
For the conditional bound a pair and bit suffice whose two incident
conditional maxima sum to at most $5/4$. Corner checks suffice by
multiaffinity. For face masses $p_i$ the averaged check gives either
two maxima summing to at most $1.36465<2\rho$ or
$p_i+\prod_{j\ne i}p_j\le1$ for some $i$. In the latter test interpolate
the three variables on face $i$ linearly at both ends, and the other
three in their two occurrences independently, grouping by the number
of upper ends. These $8\cdot27$ Bernstein coefficients suffice by
nonnegativity of the basis. The left side is smallest at a least mass
$a$, by subtraction. If $b$ is second least and $a+b>2\rho$, then
$b>\rho$ and $a+b\le1+b-b^3<2\rho$ since $3\rho^2>1$.

\begin{remark}[Pasch configuration]
The six pair variables are the vertices of the Pasch configuration,
whose four edges are the face triples. The averaged pair test on four
indices takes the mean of the two smallest face densities, since each
two faces share a pair. Thus some face has density at most $\rho$,
and the construction above attains $\rho$ on all four. Rational
approximations to its bit probabilities give finite uniform blow-ups
approaching $\rho$. This exact density Tur\'an threshold is developed in
the companion paper~\cite{Pasch}.
\end{remark}

\paragraph{Five indices with biased bits.}
On each pair label a heavier bit zero. The all-zero
graph has 23 possible types. A conditional improvement requires each
incident sum of missing probabilities below $5/4$. Each excluded slice
costs a bilinear function
of two other probabilities. Subtract the corner minima of the other
slices from the budget. Minimizing over one variable leaves a concave
minimum of two lines, so end intervals violating the budget can be
discarded, keeping the crossing bracket. Force a word if its exclusion
would exhaust a budget, and forbid a fourth word completing three
forced faces. Branch both ways on undecided words of unblocked
tetrahedra, then bisect weight intervals as necessary. All $636445$
nodes close. Both box programs reject unresolved leaves. With biased
bits the five-index witness can give averaged minimum $3/5$ while its
conditional minimum falls to $41/75$.

\paragraph{Four indices with three uniform colors.}
The optima are $5/9$
conditional and $2/3$ averaged. The latter upper bound follows from
$\rho<37/54$ and integrality. For the former write the four words
as $abd,ace,bcf,def$. Fixing $a$ gives two matrices $A_{bd},B_{ce}$,
fixing $f$ gives $Z_{bc},W_{de}$. An improvement requires at least
11 entries per pair of matrices, with $W$ disjoint from the Boolean
product $A^\top ZB$. Enumeration gives $63004$
matrix pairs and $859872$ ordered compatible pairs of these. Choose
three on either side with repetition and complete cross compatibility.
The twelve totals for $b,c,d,e$ at each color, obtained from the
corresponding row or column sums, must each reach 11. Delete edges
iteratively if even two additional best neighbors per side in some
coordinate fall short. For each surviving choice of least nodes try
all two further pairs of neighbors satisfying the cross tests with
these nodes and within each new pair. None attain all totals, even
ignoring conflicts between the two new pairs.

\paragraph{Six to eight indices.}
At six indices the conditional minimum for arbitrary finite laws is at most
$2/3$. Otherwise the expected edge count exceeds $40/3$. Since the maximum
is 14, we can fix a 14-edge realization, unique up to isomorphism. Weight each pair by
four minus its degree, totaling 18. Redraw all colors incident to
a vertex. Its new link has weight at most eight by checking all
$1024$ links avoiding triangles on old edges off the vertex. Summing
over the six vertices counts the conditional extensions at each frozen
opposite pair, so $4\cdot18\alpha\le48$.

If each face reads at most one color, even the averaged optimum is
$5/8$, attained by the binary witness. Freeze a realization with the
most edges. At most 12 edges give mean density at most $3/5$. For the
eight remaining types the verifier gives nonzero nonnegative pair
weights with weighted mean degree at most $5/2$. It tests every toggle
of faces through one pair that preserves tetrahedron-freeness and does
not increase the edge count. None increases the weighted sum. Changes
from the frozen assignment add over pairs by the single-input assumption.
Taking expectations proves the bound. At seven the preceding proof
bounds the fair averaged minimum by $25/40$, and at eight the fair
conditional minimum lies between $13/24$ and $5/8$ by the supplied
witness and the 36-edge bound rounded down in units of $1/24$.

\paragraph{Apex tests on an internal rule.}
For a finite internal palette $P$, let $A_{xy}$ be the labels allowing
a mixed arc $xy$. Whenever $a,b,c$ belong respectively to
$A_{xy},A_{xz},A_{yz}$, the word $abc$ is forbidden in $P$.
We seek a distribution on labels that always gives mixed average at
most half. This also tests an internal apex preceding the pair by using
$A_{xy}=\{a:P(x,y,a)=1\}$, so the same distribution works for all such
apices in a color- and position-resolved minimum. It suffices to prove
a bound for finite cross laws. Sample $N$ independent cross points and
erase loops on the indices. Every surviving triangle uses distinct indices,
so all exclusions hold almost surely. The expected mixed average is
multiplied by $1-1/N$.

\noindent\textit{The slice test.}\enspace
One sufficient condition is that every first and last slice indexed by
a supported label meets every rectangle of two sets of distribution
mass above half, restricting throughout to the support. Then two arcs
of weight above half with common tail forbid any positive arc between
their heads, and likewise with heads and tails interchanged. Maximize
the mixed average over cross laws using least support. Each pair of
distinct support points has an arc since otherwise the objective is
convex on their fixed combined mass. Heavy arcs thus have in- and
outdegree at most one and no loops at incident points, by using the
same heavy arc twice. For cross weights $p_x$ the gain above half is
at most $\sum_{\rm heavy}p_xp_y/2$, paid by missing loops by AM--GM.
Through four labels the slice test reduces to full first and last
projections on two labels, or meeting all $3$ by $3$ rectangles on four.
Indeed a singleton of mass above half forces a constant word, and a
pair of mass above half forces both projections. Otherwise a law on at
most four labels must be uniform on four.

\noindent\textit{Two labels supporting three words.}\enspace
The existence of such labels gives a second sufficient condition.
Apart from full projections, the only case up to symmetry is $100,101,110$.
Give the two labels equal weights and use the same least cross support.
A double arc admits both labels. Two doubles with the same tail exclude
both directions between their heads, hence double outdegree is at most
one. Cancel doubles with missing reverse against that reverse. Every
remaining double has both endpoint loops missing. Among its fellow
tails into the same head at least one direction per pair is missing.
For these last two assertions test the
three nonempty reverse masks, and for two tails all nonempty choices
of both reverses and both joining arcs, excluding the three words in
each relevant order. No joining arc can be double, by outdegree.
For total tail mass $s_y$ into $y$, the gain is at most
$\sum_y(p_y^2+s_y^2)/4$ over heads. Each loop pays at most two
quarters of its square and each tail cross term is paid by a distinct
missing arc. In particular the class rule $100,101,110$ at mass $t$
of class one has density $t-t^3$ and fails the first test on every
support. It forbids tetrahedra since the last three faces force $111$
on the first. Averaging over representatives gives sharp external
maximum $\max(t,1-t)$, attained by serving the heavier class alone.
The internal density peaks at $t=1/\sqrt3$ by differentiation and
equals $48/125$ for three of five equal labels in class one.

\noindent\textit{Signed rows.}\enspace
Fix a subset of $n$ labels, restrict the sets $A_{xy}$ to this subset and put
$G_{xy}=|A_{xy}|+|A_{yx}|-n$. Test whether two positive entries
$G_{xy},G_{yz}$ always force $G_{xz}\le-\min(G_{xy},G_{yz})$.
Then in each matrix $B=[G\ge j]-[G\le-j]$, $1\le j\le n$, the
rows at a positive entry sum to a nonpositive vector. At a positive
maximum of $p^TBp$ all supported rows would have the same positive
weighted sum by differentiation, impossible at a supported positive
entry. Summing over levels gives the test for uniform label weights.

\noindent\textit{Comparing the tests.}\enspace
For three and four internal labels we apply the tests successively,
allowing all label subsets and distributions. Each entry records the
largest number of internal words escaping the tests so far, the number
of labeled maximizers and the largest mixed density on such a maximizer.
For the last quantity we take uniform weights on all internal labels
and two freely weighted cross-colors.
\[
\begin{array}{lcc}
\toprule
 &3&4\\ \midrule
\text{Slices}&(10,6,2/3)&(24,384,1/2)\\
\text{Also two labels}&(9,40,1/2)&(24,372,1/2)\\
\text{Also signed rows}&(8,24,2/3)&(20,192,25/48)\\
\bottomrule
\end{array}
\]
We branch on whether to include each word, ruling out tetrahedra
and the forbidden projection patterns. Once a test holds, adding
words preserves it. For signed rows enumerate the four sets on $xy,yx,yz,zy$ and
delete from $xz,zx$ all labels forbidden by any of the six orders.
The resulting capacities are simultaneous since no order uses both
remaining arcs. This test uses formal vertices, so it covers coincidences.
At a leaf check the tests on the largest available palette, branching
again if deleting words might evade them at the target size. For the
last column of each tuple try all $2^{4n}$ mixed masks, reject triangles
on admitted words and maximize the quadratic at endpoints and any
interior maximum. At $25/48$ one witness has weights $5/6,1/6$ and
leaves one internal color unserved.

\subsection{Two further two-part estimates}\label{app:variants}
\paragraph{A binary internal alphabet.}
Use the notation of Section~\ref{sec:3}. For at most four cross-colors
there is also a one-sided bound
$a+t\le1$ if the first internal alphabet is binary and $s>1/2$.
We may assume $t>1/2$, and duplicate positive atoms to reach four.
Let $r,l$ be the two mask densities. Both are at most $3/4$ by
Theorem~\ref{thm:frontier}. Testing the $256$ internal rules against
the $64$ edge colorings gives the following cases up to complementing
bits and reversing vertex order (which also transposes the masks).
With at most one word or two words repeating different bits, $a\le1/4$.
For two words repeating the same bit the possibilities are $001,010$
or $001,100$. Three words reduce to $001,010$ and one of $011,101,110$.
The respective bounds $r+l\le5/4,9/8$ below give, for the larger
internal mass $f$,
\[
 a+t\le 2f^2(1-f)+1/2+f/4,\qquad
 a+t\le f(1-f)(1+f)+3(1+f)/8,
\]
respectively. Both gaps from one have positive Bernstein coefficients
on sixteen equal subintervals of $[1/2,1]$.
After rescaling to $[0,1]$, the coefficient of $\binom3i x^i(1-x)^{3-i}$
for $\sum_j a_jx^j$ is $\sum_{j\le i}a_j\binom ij/\binom3j$ by expansion.
Four words reduce to $001,010,101,110$. Exchange bits so $r>1/2$.
For mass $1/2+u$ on zero we have
$8(1-t-a)=(4u-r+l)^2+4(1-r-l)-(r-l)^2$.

\noindent\textit{Checking the mask inequalities.}\enspace
It remains to verify the two sum bounds and the nonnegativity of
$4(1-r-l)-(r-l)^2$. Enumerate the mask for bit zero up to relabeling. Each
admitted word forbids the remaining one
or two arcs of the mask for bit one whenever the arcs for zero occur in a candidate
triangle. In the four-word case add the conflicts from every compatible
opposite mask up to transposition, requiring its density above half.
Enumerate maximal independent sets in the resulting graph with loops
by branching on a pivot or its conflicts. These suffice by monotonicity
in $l$. The two cases with two words, the case with three and the case with
four give
$3044,3044,13356,6270376$ checks. Use the same simplex coefficient
test, subdividing as for four colors. With $A=2r-1,B=2l-1$, the
last target is $8(A+B)+(A-B)^2\le0$, allowing addition of nonnegative
multiples of $Y$. Also $3A+2B\le0$ suffices, by monotonicity in $B$
and the value $A(25A/4-4)$ at $B=-3A/2$, since $0<A\le1/2$.

\paragraph{Small excess.}
Test B in Section~\ref{sec:3} can fail for arbitrarily small $X>0$.
Partition the space into $P,U$ of masses $p=1/2+\epsilon^2$,
$u=1/2-\epsilon^2$, with $A\subset U$, $B\subset P$ of masses
$\epsilon,\epsilon^2$ for small $\epsilon>0$. Put
\[
 S=P\times\Omega,\quad M_0=(P\times U)\cup(U\times P),\quad
 H=M_0\cup(A\times U),\quad L=M_0\setminus(A\times P).
\]
All masks opposite $S$ below avoid $P^2$, ensuring compatibility.
For $I=J=L$ exactly the two orders ending in $H$ have witnesses, so
$K=4$. For $I=L\cup(A\times B)$ and $J=L\setminus(U\times B)$
only $(I,H,J)$ is added, so $K=3$. These assertions follow by trying
the four blocks $B,P\setminus B,A,U\setminus A$ in each slot. In both
cases $X=2\epsilon u-4\epsilon^4$
and $\min(V,W)=-2\epsilon p+O(\epsilon^2)$, so $\min(V,W)/X\to-1$,
violating the respective bounds $-3,-5/3$.

\paragraph{A strip as partner.}
Despite the failure of test B, \eqref{eq:two-cap} holds for this strip
$S$ at every $p>1/2$.
For a compatible mask $F$ the integral in \eqref{eq:rectangle} is
$|F\cap P^2||F|=0$, so $F$ misses $P^2$ almost everywhere. An absent order has sum
of the three conditional densities at most two on each of $UUP,UPU,PUU$.
Summing counts each of the three potentially nonzero blocks of each
mask once. As $u^2\le pu$, we get
$|H|+|I|+|J|\le6pu$. Thus $K>0$ implies
$(X-V)+(X-W)\ge3X+3Y^2$ with $Y=2p-1$.
For $z=T/X$ this gives
\[
 \E K\le\frac{8(1-z)}{3+3Y^2/X}\le3-Y(1+2z).
\]
The last comparison is affine in $z$ and immediate at one. At zero
the difference after clearing the denominator is
$1-3Y+3(3-Y)Y^2/X\ge1-3Y+15Y^2>0$ since $X,Y\le1/2$.
A general partner need not force such an empty square. On $U,W,P$
of masses $0.60,0.05,0.35$, take
$S=(U\cup P)^2\setminus U^2$ and
$H=((U\cup W)\times\Omega)\cup(\Omega\times W)$.
These compatible masks have densities $0.5425,0.6675$. Both projections
of $H$ are full, and every empty square of $H$ lies in $P^2$ up to null sets.

\subsection{Flat codegrees}

\begin{remark}[Pairwise independence on four vertices]
Give the empty graph mass $1/9$ and each three-face graph mass $2/9$. The four face
bits are pairwise independent of mean $2/3$. No exchangeable extension to
eight vertices has this marginal, since averaging on eight vertices
would give $112/3>36$ expected edges, contrary to the count in the
proof of Proposition~\ref{prop:small-census}.
\end{remark}

We next ask what happens when almost every pair has the same
codegree. The following calculation shows that in the two-block
setting below, compensation forces a gap between the mean codegree of
cross pairs and that of pairs within blocks.

Let $H$ be a symmetric measurable $[0,1]$-valued kernel on the cube of
a probability space $V$, with pair codegree $g(x,y)=\int H(x,y,z)\,dz$.
First suppose $V$ has two blocks of masses $p,q>0$ with internal
densities $a,b\le d-\varepsilon/2$, where $d=1/2+\varepsilon$ and
$\varepsilon>0$.
Write $r,s$ for the two mixed densities and
$x=pa+qr$, $y=ps+qb$, $z=pr+qs$ for the three pair averages.
If $x,y\ge d$, put $A=p^2+q^2$ and $M=(p^2x+q^2y)/A$. Then
\[
 z-M=\frac{A-pq}{A}\left(\frac{px}q+\frac{qy}p\right)
       -\frac{p^2a}q-\frac{q^2b}p
 \ge \frac{p^3+q^3}{pq}\frac{\varepsilon}2.
\]
Here $A-pq=p^3+q^3$. Conditioning on whether the pair crosses gives
\[
 \operatorname{Var}(g)\ge 2pqA(z-M)^2
 \ge\frac{A(p^3+q^3)^2}{2pq}\varepsilon^2\ge\frac{\varepsilon^2}{16}.
\]

\begin{theorem}[Flat codegrees]\label{thm:flat}
Let $H$ be a symmetric measurable $[0,1]$-valued kernel on the cube
of a probability space, with $\int H(x,y,z)\,dz=d$ almost everywhere.
Put $F(U)=\int_{U^3}(d-H)$. Suppose $U_1,\ldots,U_K$ partition the
space and $U_j$ maximizes $F$ among measurable subsets of the remainder
after the earlier sets are removed. Then
\[
 \sum_{j=1}^K F(U_j)\le7F(U_1).
\]
The constant is best possible even on atomless spaces.
\end{theorem}

\begin{proof}
We compare each chosen block with its union with any later block.
The hypothesis $g=d$ almost everywhere lets us sum these inequalities
exactly.
Write $T(U,W,Z)$ for the integral of
$d-H$ on $U\times W\times Z$, so $T(V,W,Z)=0$. Put $F(U)=T(U,U,U)$.
For an exhaustive partition $U_1,\ldots,U_K$ let $D_i$ here denote
the integrated deficit $F(U_i)$ and put $S=\sum_i D_i$.
Assume $U_i$ maximizes $F$ over all measurable subsets of the remainder
$\bigcup_{j\ge i}U_j$, including the empty set. Thus $0\le D_i\le D_1$.
Writing $T_{ijk}=T(U_i,U_j,U_k)$ we have
$\sum_{i\ne j}T_{iij}=-S$. For $i<j$ maximality gives
\[
 3(T_{iij}+T_{ijj})=F(U_i\cup U_j)-D_i-D_j\le-D_j.
\]
Summing yields $\sum_j(j-1)D_j\le3S$. Consequently
\[
 4S\le\sum_j(8-j)D_j\le\sum_{j=1}^7(8-j)D_1=28D_1.
\]
This proves $S\le7D_1$.

\noindent\textit{Sharpness on seven blocks.}\enspace
Take $0<d<1$, seven equal blocks and $H=d-\eta B$ with
$0<\eta\le\min(d,1-d)$, where the symmetric array $B$ has entries
$1,-1/6,1/15$ on one, two and three distinct indices, respectively.
Every pair sum vanishes in $B$. For fractions $w_i\in[0,1]$ of the
blocks chosen, the deficit divided by $\eta/7^3$ is
\[
 \sum_{i,j,k}B_{ijk}w_iw_jw_k
 =\frac{49}{30}\sum_i(w_i-\bar w)^3,\qquad \bar w=\tfrac17\sum_iw_i .
\]
A positive maximum uses both endpoints by translation and dilation.
Let $\sigma^2$ be the variance of the seven coordinates. At an interior
coordinate the first derivative of the sum of cubes gives
$(w_i-\bar w)^2=\sigma^2$, and its second derivative
$30(w_i-\bar w)/7$ forces $w_i=\bar w-\sigma$. Hence $\bar w>\sigma$.
The endpoint deviations alone still have mean square $\sigma^2$,
forcing $1-\bar w<\sigma$. Then each positive deviation has magnitude
less than $\sigma$ and each negative one at least $\sigma$, contradicting
positivity of the third moment since the deviations sum to zero.
At a vertex with $s$ ones the normalized value is
$s(7-s)(7-2s)/30\le1$, with equality for $s=1,2$.
Thus successive single blocks are maximizers and $S=7D_1$.
\end{proof}

\paragraph{Equal blocks.}
For $K\ge3$ equal blocks take $d=1/2+\varepsilon$,
$0<\varepsilon\le1/4$, and $H=d-\varepsilon B$ with entries of $B$
now $1,-1/(K-1),2/((K-1)(K-2))$ in the same order. Again $g=d$.
At the lower threshold $d-\varepsilon/2$ successive single blocks
maximize the deficit. Indeed, up to scale its array is $B-1/2$.
Subtracting the smallest selected fraction from every coordinate
preserves the $B$ term by zero contraction and can only decrease the
penalty $(\sum_i w_i)^3/2$.
With a zero coordinate every contributing off-diagonal entry is
nonpositive, since for $K=3$ no three distinct indices contribute.
For a largest fraction $w$, the terms with two copies of its index
and one of any other fraction $v$ contribute at most $-3w^2v/2$,
covering $v^3/2$. This leaves at most $w^3/2\le1/2$ as required.

\paragraph{Fragmentation.}
Even with successive maximization, a fixed mass can contribute arbitrarily
little to the sum at threshold $d$ itself. For $K=k+1\ge3$ give the first block mass
$1/2$ and each other block mass $1/(2k)$. Let $x,w_1,\ldots,w_k$ be
the chosen fractions and put $u_i=w_i-x$. Prescribe
\[
 F=\frac{\varepsilon}{8k^3}G(u),\qquad
 G(u)=2\sum_i u_i^3-\left(\sum_i u_i\right)^3 .
\]
This defines a symmetric step kernel by taking the ordered coefficients
of $F$ and dividing by the three block masses to obtain $d-H$.
Translation invariance gives zero contraction by differentiating along
the all-ones vector. Indexing the first block by zero, the entries of
$(d-H)/\varepsilon$ are
\[
 B_{000}=1-2/k^2,\quad B_{00i}=-B_{000},\quad
 B_{0ij}=1-2\ind_{i=j}/k,\quad B_{ij\ell}=2\ind_{i=j=\ell}-1
 \qquad(i,j,\ell>0).
\]
Thus $H$ takes values in $[0,1]$ and every internal density is at most
$d-\varepsilon/2$. For $v_i=\max(-u_i,0)$, convexity gives
$\sum v_i^3\ge(\sum v_i)^3/k^2$, whence
\[
 G(u)\le 2k(1-x)^3+(1-2/k^2)\Big(\sum_i v_i\Big)^3\le k^3-2k.
\]
Indeed $\sum v_i\le kx$ and $2k\le k^3-2k$.
The first block alone attains this. Subsequently $x=0$ and for
$s=\sum w_i$ we have $G\le 2\min(s^3,s)-s^3\le1$, attained by any
remaining single block. Their total deficit is $\varepsilon/(8k^2)$
at total mass $1/2$. These are scalar examples with no tetrahedron-free
realization asserted.

\subsection{A bipartite apex construction}

The next example isolates the danger of testing too few pairs. Every
pair meeting a specified block can have normalized codegree strictly
above half, while pairs outside that block have much smaller codegree.
Take two parts of limiting masses $p,1-p$ with $0<p<1$ and no internal edges.
Give the cross pairs independent bits with probability $q$ of one.
Two vertices of the first part form an edge with a vertex of the second
unless both bits are one. Orient the second part by a regular tournament.
For $v\to w$ there and $u$ in the first part, accept $uvw$ exactly when
the bit on $uw$ is one. A tetrahedron would have split $2+2$ and both
bits at the head would have to be one, a contradiction.

Put $N=1-q^2$ and $B=2-q^2-q/2$. The limiting normalized codegrees
within the first part, across at bit $i$, and within the second part are
\[
 d_{11}=(1-p)N,\qquad c_i=p(1-iq)+(1-p)(q+i)/2,\qquad d_{22}=pq.
\]
Indeed let $b$ be a nearest odd integer to $(1-p)n$ and let each
vertex beat the next $(b-1)/2$ cyclically. The respective means are
$bN$, $(n-b-1)(1-iq)+(b-1)(q+i)/2$ and $(n-b)q$. The focal bit decides
at in-neighbors and a fresh bit at out-neighbors. Conditional on the
focal bit when present, distinct extensions are independent. The tail
bound above with error $n^{3/4}$ and a union bound give simultaneous
convergence in probability. For fixed $0<p,q<1$ both bits occur with
probability tending to one.

At $(p,q)=(13/29,1/4)$ we obtain $d_{11}=c_0=15/29$ and $c_1=79/116$,
while the omitted pairs have rate $13/116$. These are limiting values,
since the exact proportions would make the second size even.

\noindent\textit{Optimizing the tested minimum.}\enspace
In this family $(1-q/2)d_{11}+Nc_0=N$, so the
minimum is at most $N/B$ for $0<q<1$. With
$q_*=2-\sqrt3$ and $\lambda=(24-4\sqrt3)/33$,
\[
 \lambda B-N=(1-\lambda)(q-q_*)^2 .
\]
At $q_*$ we have $B>1$. Taking $1-p=1/B$ gives $d_{11}=c_0=\lambda$
and $B(c_1-c_0)=(1-q)^2/2+q^3>0$. At $q=0,1$ the tested minimum is
at most $1/2,0$ respectively, omitting absent bits.

\noindent\textit{A finite realization.}\enspace
For an explicit finite existence bound use $q=4/15$ and sizes
$179k,225k$ with $k=29\cdot500001$. Then $n=5\,858\,011\,716$ and
each tested mean is at least $209n/404-2=15n/29+L$ with
$L=n/11716-2$. The probability of any tested count at most $15n/29$
is at most $n^2\exp(-2L^2/n)<n^2\,2^{-85}<1$. One can also obtain
equality by deleting surplus edges through one first-part pair down
to the integer $15n/29$, costing each cross pair at most one.
The certificate checks the masks and arithmetic,
reducing the optimum identity modulo $s^2-3$ for $s=\sqrt3$.

\subsection{Covering by two complement links}\label{app:links}

For a tetrahedron-free $3$-graph on $n$ vertices write $F_x$ for the
complement of the link at $x$ on the other $n-1$ vertices. For $x,y$
let $A$ be their common extension set, $a=|A|\ge2$, $C=\binom a2$
and $e_x=e(F_x[A])$. Every pair in $A$ lies in $F_x$ or $F_y$,
since an uncovered pair completes a tetrahedron. Thus $e_x+e_y=C+b$
where $b$ counts double covers. Allow $x\to y$ when $e_x\ge C/2$.

Choose the direction with the larger score and break ties by the
shorter forward arc. Even when the minimum codegree exceeds half of
$n-2$, this rule can give a regular tournament. On $\mathbb Z/n\mathbb Z$
omit all translates of $\{0,i,j\}$ for the pairs $ij$ in the middle
column. The last column gives the outgoing differences.
\[
\begin{array}{c|l|l}
 n & ij & \text{differences}\\ \hline
 7 & 13,15 & 1,2,3\\
 9 & 12,14,25,26 & 2,3,5,8\\
 11& 12,13,17,26,28,37 & 2,3,5,7,10
\end{array}
\]
The certificate tests every four-set and counts both
scores at every pair, giving minimum codegrees $3,4,5$.
At eleven the steps $+3$ are forced, with counts $9,7$ out of $15$.

\noindent\textit{The finite correction.}\enspace
Write $F_x$ also for its adjacency matrix, $p=e(F_x)/\binom{n-1}2$
and $J$ for the all-ones matrix. An allowed direction gives
\[
 a^{-2}\ind_A^T(F_x-pJ)\ind_A=2e_x/a^2-p
 \ge 1/2-p-1/(2a).
\]
The correction is necessary. At nine the ordered pair $(0,1)$ gives
$e_0=3$, $a=4$, hence $6/16-3/7=-3/56$. Nor does a single complement
link force $\lambda_2(F_x)\ge(1/2-p)a$. Take
$F_x=K_{k,k}\sqcup K_{1,k}$ and $y$ the star center.
Then $a=2k$, $p\le1/3$ by the maximum degree and $e_x/C=k/(2k-1)$.
Each bipartite component has nonzero eigenvalues $\pm\sqrt{e}$ for
its edge count $e$, so $\lambda_2=\sqrt k<k/3$ for $k>9$.

\paragraph{When both directions qualify.}
In fact the threshold rule can allow every tournament on the same
graph at minimum codegree $(1/2-o(1))(n-2)$. Use independent fair pair bits,
taking $ijk$ for $i<j<k$ when the bits on $ij,ik$ differ.
The least vertex precludes a tetrahedron. On eight vertices the bits
\texttt{1101100010101010011100101000}
in lexicographic order force the cycle $4\to5\to7\to4$ with labels starting at zero.

Delete each present edge independently with probability $\eta=N^{-1/4}$
where $N=n-2$. Each surviving codegree is binomial with parameters
$N,(1-\eta)/2$ conditional on its bit, so all are at least
$(1/2-\eta)N$ with probability tending to one. For fixed $x,y$ expose
all bits incident with either and the deletion decisions on triples
through $xy$, determining $A$. If $\ell$ members follow $x$, at most
$\ell^2/4$ pairs among them can be link edges at $x$ by bipartiteness.
Each other pair uses its own fresh bit. The surviving link-edge
indicators at $x$ are conditionally independent with mean sum at most
\[
 (1-\eta)\left(\frac{C-\binom\ell2}{2}+\frac{\ell^2}4\right)
 \le (1-\eta)(C/2+a/4)\le C/2-\eta C/4
\]
for $a\ge N/4$ and $N$ large. The probability of at least $C/2$
survivors is then at most $\exp(-\eta^2 C/8)$. Summing over ordered
pairs shows that both directions qualify strictly everywhere with high
probability. This conclusion concerns the threshold rule alone.

\paragraph{Two weaker forms of the covering condition.}
For fractional complement weights the four face weights may sum to at
least one everywhere while few weights vanish. On seven equal classes
use the missing-triple bit of the cyclic example for three different
labels, $1/2$ for two labels and $1/4$ for one. The four-face bound
follows by counting repeated labels or by tetrahedron-freeness.
For different and equal root labels the means are $12/28,13/28$,
but the zero sets have measures $3/7,0$ respectively.

For fixed ordered roots, let $u$ be the probability that two further
vertices both belong to $A$, $b$ the probability of this event with a
double cover and $z$ the difference of the probabilities of the two
single covers. The two margins, obtained by doubling the respective cover
probabilities and subtracting $u$, are $b\pm z$. Even knowing all
moments of $(u,b,z)$ through degree two need not determine whether
any direction is forced. The exact rational targets in the certificate
for $(\E u,\E b,\E u^2,\E ub,\E b^2,\E z^2)$ start with
\[
 (0.279594443,0.052069331,0.078174526,0.014556202,0.003319563,0.003247802)
\]
(truncated). Use $b$ supported on $0,\E b^2/\E b$ with the stated mean.
Take $u$ affine in $b$ to match $\E u,\E ub$, adding independent symmetric
noise on $0,\pm1/200$ to match $\E u^2$. Set $z=0$ or $\pm cb$ with
symmetric signs and nonzero multiplier probability $\E z^2/(c^2\E b^2)$.
For $c=99/100,3/2$ the program checks all probabilities, moments and
$0\le b\le u-|z|$, $0.513^2<u\le1$. Only the second law gives positive
mass to $|z|>b$. These are laws of projected data, with no assertion
of joint realizability across root pairs.

\end{document}